\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem,needspace,xurl}
\usepackage[hidelinks,unicode]{hyperref}
\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}
\DeclareMathOperator{\sgn}{sgn}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\title[Conjectures on $p$-adic continued fractions]{On several conjectures concerning $p$-adic continued fractions}
\author{}
\thanks{Tomislav Pejkovi\'c proposed the topic and guided the research presented in this paper. Department of Mathematics, Faculty of Science, University of Zagreb, Bijeni\v{c}ka cesta~30, 10000 Zagreb, Croatia (\texttt{pejkovic@math.hr}).}
\date{}
\hypersetup{pdftitle={On several conjectures concerning p-adic continued fractions}, pdfauthor={},
  pdfsubject={Number Theory (math.NT)},
  pdfkeywords={p-adic continued fractions, quadratic irrationals, periodicity, real convergence, Jacobi--Perron algorithm}}
\begin{document}

\begin{abstract}
Let $p$ be an odd prime and let $h\ge2$ be even. If $(p,h)\ne(3,2)$,
infinitely many real and infinitely many imaginary quadratic fields have
the form $\mathbb Q(\sqrt D)$, where $D$ is an integer whose $p$-adic square
roots have least period $h$ under Browkin's second algorithm. For $(p,h)=(3,2)$,
we give two radicands and bound all such radicands in terms of their preperiods.
We prove eventual periodicity for quadratic inputs to the fourth algorithm of
Wang and Deng at $p=5$ and to Yasutomi's simultaneous algorithm for real
quadratic fields at $p=3$. The real approximation error after $n$ digits is
$O(n^{-3})$ for Ruban's expansion of a quadratic irrational and for
Schneider's expansion of a quadratic $p$-adic unit. For both Browkin
algorithms and the alternating algorithm of Murru and Romeo, we determine
the real and $p$-adic approximation exponents in terms of the reduced
denominator for Haar-almost every input. The real limit is transcendental
and has finite irrationality exponent.

In each cubic field embedded in $\mathbb Q_p$, a suitable generator gives eventual
periodicity for every basis $1,x,y$ in a variant of the algorithm of Saito,
Tamura and Yasutomi that computes the translation after inversion and row
reduction. Computing the translation from the input gives nonperiodic
expansions on a dense set of bases in every degree at least two.
For the $p$-adic Jacobi--Perron algorithm we construct pairs of Liouville
numbers on a rational line with infinite expansions that are not eventually
periodic. We also prove an irreducibility conjecture for a sequence of
polynomials arising from a Pell equation.
\end{abstract}
\maketitle

\noindent\textbf{Use of artificial intelligence.}
The research was carried out under human direction from the choice of topic and research questions to the selection of results for the paper. OpenAI's ChatGPT 6 and Anthropic's Claude Opus 5.5 assisted in developing arguments, checking examples and drafting the manuscript. OpenAI's ChatGPT 6.2 Astra developed further constructions and proofs, checked the computations and references, and revised the manuscript. Anthropic's Claude subsequently reviewed the full manuscript and suggested improvements to the proofs and exposition. The human review did not include an independent check of every proof.

\section{Introduction}
Several continued fraction algorithms expand quadratic irrationals in $\mathbb Q_p$. The choice of partial quotients affects periodicity and the behavior of the rational convergents in $\mathbb R$. Romeo surveys these algorithms and their history~\cite{RomeoSurvey}.

Section~\ref{sec:bii} concerns Browkin's second algorithm. Murru, Romeo and Santilli~\cite[Conjecture~20]{MRS} ask whether, for every odd prime $p$ and every positive even integer $h$, infinitely many nonsquare integers have a square root with least period $h$. Theorems~\ref{thm:periods} and~\ref{thm:signed-fields} give infinitely many distinct real quadratic fields and infinitely many distinct imaginary quadratic fields for every pair except $(3,2)$. Browkin~\cite[Lemma~2]{Br2} had constructed examples of period two for $p\ge5$. The period-four construction of Murru, Romeo and Santilli~\cite[Theorem~18 and Corollary~19]{MRS} works for $p\ge5$. At $p=3$ the odd-step correction changes their word. Proposition~\ref{prop:h4} gives a family valid at every odd prime. Our construction adapts the palindromes of Capuano, Murru and Terracini~\cite{CMT} to Browkin's correction at the odd steps. At $p=3$ the square roots of $171$ and $13851$ have period two, with least preperiods $10$ and $40$. A bound for the radicand in terms of the preperiod restricts any further examples. Infinitude in this case remains open.

Section~\ref{sec:periodicity} treats periodicity for quadratic inputs. Wang and Deng use the half-trace of each complete quotient to choose its partial quotient. Yasutomi uses a chosen real embedding in his simultaneous algorithm. For the fourth algorithm of Wang and Deng the complete quotients of every quadratic irrational are eventually periodic at $p=5$. We determine the sharp eventual bound on their denominators and give sufficient conditions for periodicity of the fifth algorithm. For Yasutomi's simultaneous algorithm we prove periodicity at $p=3$ and show that the real convergents tend to the image of the input under the chosen embedding. For each $p\ge5$, inputs of period two in every admissible real quadratic field can converge to the other real conjugate. For Yasutomi's separate algorithm with a choice of sign we describe periodic orbits and the accuracy of their convergents.

Capuano, Veneziano and Zannier~\cite[Proposition~4.5]{CVZ} proved real convergence for every quadratic Ruban expansion. In Section~\ref{sec:ruban} we bound the error after $n$ digits by $O(n^{-3})$. Corollary~\ref{cor:schneider-cubic} gives the same bound for Schneider's expansions of quadratic $p$-adic units, improving the exponent in \cite[Theorem~2.3]{PejSchReal}. Section~\ref{sec:romeo-det} treats Browkin's two algorithms and the alternating algorithm of Murru and Romeo~\cite{MR24}. For these algorithms, convergence to a real conjugate at a rate faster than every inverse power, even along a subsequence, forces eventual periodicity. Romeo asks whether convergence to a real conjugate alone forces eventual periodicity~\cite[Conjectures~2 and~17]{RomeoReal}. Section~\ref{sec:romeo-metric} treats the same three algorithms with respect to additive Haar measure on $\mathbb Q_p$. For almost every input the real limit is transcendental with finite irrationality exponent. Theorem~\ref{thm:romeo-haar} gives the exponential rate of convergence, and Corollary~\ref{cor:ordinary-denominator-rates} gives the real and $p$-adic exponents in terms of the reduced denominator.

In dimension two, Section~\ref{sec:sty-cubic} studies a version of the algorithm of Saito, Tamura and Yasutomi in which the rational constants are reduced after inversion and row reduction. We prove periodicity for all cubic bases in the stated domain. For the translation evaluated on the input in formula~(4) of the arXiv version of \cite{STY}, Corollary~\ref{cor:sty-dense-higher} gives, in every degree at least two, a dense set of bases whose expansions are not eventually periodic. The same bases reach the fixed power basis in one step when the constants are reduced after inversion. Section~\ref{sec:jp} constructs pairs of Liouville numbers on a rational line with infinite, nonperiodic $p$-adic Jacobi--Perron expansions, answering a question of Murru and Terracini~\cite[Conjecture~1]{MT20}. In Section~\ref{sec:poly}, Theorem~\ref{thm:irreducible} proves an irreducibility conjecture of Capuano, Mula, Terracini and Veneziano~\cite[Conjecture~4.29]{CMTV}. We also relate their prime-value conjecture to two classical sequences and bound the common divisors of terms at a fixed distance.

\section{Preliminaries}\label{sec:prelim}
Unless otherwise stated, $p$ is an odd prime. We write $v_p$ for the valuation normalized by $v_p(p)=1$, put $v_p(0)=+\infty$, and write $|x|_p=p^{-v_p(x)}$. An absolute value without a subscript is the usual real or complex absolute value, and $x'$ denotes the other conjugate of a quadratic irrational $x$. The sign of a nonzero rational number refers to its real sign. The prime-to-$p$ part of $\pm p^k m\in\Z[1/p]\setminus\{0\}$, where $m>0$ and $p\nmid m$, is $m$.

Put $\Sigma_p=\{-(p-1)/2,\ldots,(p-1)/2\}$. Browkin's balanced truncations~\cite{Br1,Br2} are the unique representatives satisfying
\begin{align}
&s(x)\in\Z[1/p]\cap(-p/2,p/2), &&x-s(x)\in p\Zp,\label{eq:s}\\
&t(x)\in\Z[1/p]\cap(-1/2,1/2), &&x-t(x)\in\Zp.\label{eq:t}
\end{align}
For a $p$-adic unit, $s(x)$ is the nonzero element of $\Sigma_p$ congruent to $x$ modulo $p$.

In the one-dimensional algorithms with partial numerators equal to one, the complete quotients $\alpha_n$ and partial quotients $a_n$ satisfy
\begin{equation}\label{eq:step}
 \alpha_{n+1}=\frac1{\alpha_n-a_n}.
\end{equation}
We write $[a_0;a_1,a_2,\ldots]$ for the expansion and use an overline for a repeated word. Period length always means minimal eventual period. The minimal preperiod is the least index at which a periodic tail begins. For a parity-dependent algorithm, complete quotients are compared only at indices of the same parity.

Put $M(a)=\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$. Matrices act by M\"obius transformations, so
\[
 [a_0;a_1,\ldots,a_m,z]=M(a_0)\cdots M(a_m)\cdot z.
\]
Finite words are interpreted projectively by these products. We use continuants $K()=1$, $K(a_1)=a_1$ and
\[
 K(a_1,\ldots,a_m)=a_mK(a_1,\ldots,a_{m-1})+K(a_1,\ldots,a_{m-2}).
\]
For $m\ge2$ these continuants give
\[
 M(a_1)\cdots M(a_m)=
 \begin{pmatrix}
 K(a_1,\ldots,a_m)&K(a_1,\ldots,a_{m-1})\\
 K(a_2,\ldots,a_m)&K(a_2,\ldots,a_{m-1})
 \end{pmatrix}.
\] The determinant is $(-1)^m$, and reversing a word leaves its continuant unchanged.

\section{Prescribed period lengths for Browkin's second algorithm}\label{sec:bii}
Murru, Romeo and Santilli asked whether every even period occurs for infinitely many square roots of integers under Browkin's second algorithm \cite[Conjecture~20]{MRS}. We adapt the palindromic construction of Capuano, Murru and Terracini for Browkin's first algorithm \cite[Theorem~5.6]{CMT} to the alternating truncations and the sign correction in Browkin~II.

\begin{theorem}\label{thm:periods}
Let $p$ be an odd prime and let $h\ge2$ be even. There is a nonsquare integer $D$ such that a square root of $D$ in $\Qp$ has a Browkin~II expansion of minimal period $h$. If $(p,h)\ne(3,2)$, there are infinitely many such integers $D$.
\end{theorem}

\subsection{Admissible expansions}
Browkin's second algorithm \cite{Br2,MRS} starts at $\alpha_0=\alpha$ and uses \eqref{eq:step} with
\begin{equation}\label{eq:bii}
 a_n=\begin{cases}
 s(\alpha_n),&n\text{ even},\\
 t(\alpha_n),&n\text{ odd and }|\alpha_n-t(\alpha_n)|_p=1,\\
 t(\alpha_n)-\sgn t(\alpha_n),&n\text{ odd and }|\alpha_n-t(\alpha_n)|_p<1.
 \end{cases}
\end{equation}
For $n\ge1$, odd complete quotients have norm greater than $1$ and even complete quotients have norm $1$. Indeed, an even remainder belongs to $p\Zp$, while the correction at an odd step makes the remainder a unit. Thus even partial quotients from index $2$ on are nonzero elements of $\Sigma_p$, and odd partial quotients are nonintegral. Every eventual period is consequently even. Negating the input negates all partial quotients, so the period length of a square root does not depend on its sign.

\begin{definition}
A finite or infinite sequence $(b_n)$ with consecutive indices is \emph{admissible} if $b_n\in\Sigma_p\setminus\{0\}$ for even $n$, and $b_n\in\Z[1/p]$ with $|b_n|_p>1$ for odd $n$, subject to the following condition. An odd entry is either \emph{uncorrected}, with $|b_n|<1/2$, or \emph{corrected}, with $1/2<|b_n|<1$. In the latter case its next entry, when present, must be $-\sgn b_n$.
\end{definition}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:real}
Let $(b_n)_{n_0\le n\le N}$ be admissible.
\begin{enumerate}
\item If $N<\infty$, let $Z\in\Qp$ satisfy $|Z|_p=1$ when $N+1$ is even and $|Z|_p>1$ when $N+1$ is odd. If $b_N$ is corrected, assume also $Z\equiv-\sgn b_N\pmod p$. Then $[b_{n_0};\ldots,b_N,Z]$ is defined and the algorithm, started at index $n_0$, produces the displayed partial quotients and the complete quotient $Z$.
\item If $N=\infty$, the continued fraction converges in $\Qp$ and is the expansion of its limit under the algorithm started at index $n_0$.
\end{enumerate}
In both cases the complete quotients satisfy $|\xi_n|_p=1$ and $\xi_n\equiv b_n\pmod p$ at even indices, and $|\xi_n|_p=|b_n|_p$ at odd indices.
\end{lemma}

\begin{proof}
For a finite word, backwards evaluation by $\xi_n=b_n+1/\xi_{n+1}$ gives the stated norms and congruences, so no complete quotient vanishes. At even indices these identify $s(\xi_n)=b_n$. At an uncorrected odd entry, $t(\xi_n)=b_n$ and $\xi_n-b_n=1/\xi_{n+1}$ is a unit. At a corrected entry put $\tau=b_n-\sgn b_n$. Then $|\tau|<1/2$, $\sgn\tau=-\sgn b_n$ and
\[
 \xi_n-\tau=\sgn b_n+1/\xi_{n+1}\in p\Zp,
\]
because $\xi_{n+1}\equiv-\sgn b_n\pmod p$. Thus $t(\xi_n)=\tau$ and its correction is $b_n$.

For a tail beginning at index $i$, its continuant denominators satisfy $|B_j|_p=\prod_{n=i+1}^j|b_n|_p$ for $j\ge i$, with $B_i=1$. Indeed, $B_{i+1}=b_{i+1}$, and $|b_jb_{j-1}|_p>1$ gives $|b_jB_{j-1}|_p>|B_{j-2}|_p$ in each subsequent recurrence. Hence $|B_j|_p\to\infty$. The determinant identity gives convergence of this tail, as in \cite[Lemma~1]{Br2}. Apply the finite case to truncations ending at an even index, taking the final even digit as the terminal complete quotient $Z$. Their complete quotients have the stated norms and congruences, which pass to the limits since the corresponding spheres and residue classes are closed. The limits are nonzero, and the preceding verification of the algorithm applies to each tail.
\end{proof}

We shall repeatedly use the following observation. If a periodic word contains an entry whose $p$-adic norm is strictly greater than that of every other entry, its length is the minimal period. Indeed, a shorter minimal period would divide the displayed length and repeat that entry within the word.

\subsection{A palindromic construction}
\begin{lemma}\label{lem:pal}
Let $c_0,\ldots,c_j,\mu\in\Q$, put $\Gamma=M(c_0)\cdots M(c_j)=(g_{ik})$ and $\delta=\det\Gamma=(-1)^{j+1}$, and define
\[
 \Phi(\mu)=\frac{g_{11}(g_{11}\mu+2g_{12})}{g_{21}(g_{21}\mu+2g_{22})}
\]
when the denominator is nonzero. If $\Phi(\mu)$ is defined and $\xi\ne0$ satisfies
\begin{equation}\label{eq:pal}
 \xi=[c_0;c_1,\ldots,c_j,\mu,c_j,\ldots,c_1,\xi+c_0],
\end{equation}
then $\xi^2=\Phi(\mu)$. If $g_{11}g_{21}\ne0$, put $A=g_{11}/g_{21}$ and $B=g_{21}/g_{11}$. Then
\begin{align}
 \Phi(\mu)&=A^2-\frac{2\delta A}{g_{21}(g_{21}\mu+2g_{22})},\label{eq:mob-E}\\
 \frac1{\Phi(\mu)}&=B^2+\frac{2\delta B}{g_{11}(g_{11}\mu+2g_{12})},\label{eq:mob-O}
\end{align}
wherever the expressions are defined.
\end{lemma}

\begin{proof}
The matrices $M(a)$ are symmetric and the translation $z\mapsto z+c_0$ is $M(c_0)M(0)$. Hence the right side of \eqref{eq:pal} is $S\cdot(1/\xi)$, where
\[
 S=\Gamma M(\mu)\Gamma^T=
 \begin{pmatrix}s_1&s_2\\s_2&s_3\end{pmatrix},\qquad
 s_1=g_{11}(g_{11}\mu+2g_{12}),\quad
 s_3=g_{21}(g_{21}\mu+2g_{22}).
\]
Thus $\xi=(s_1+s_2\xi)/(s_2+s_3\xi)$ implies $s_3\xi^2=s_1$. The other two identities follow from $g_{11}g_{22}-g_{12}g_{21}=\delta$.
\end{proof}

We use two settings for the prefix $(c_0,\ldots,c_j)$, with every odd-position entry uncorrected.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[(E)] The integer $j\ge0$ is even and the prefix is admissible from index $0$. Put
\[
 A=\frac{g_{11}}{g_{21}},\qquad \mu_\infty=-\frac{2g_{22}}{g_{21}}.
\]
Here $A$ is a $p$-adic unit congruent to $c_0$ modulo $p$. For $j\ge2$ we have $\mu_\infty=-2/[c_j;c_{j-1},\ldots,c_1]$, and for $j=0$ we have $\mu_\infty=0$.
\item[(O)] The integer $j\ge1$ is odd and the prefix is admissible from index $1$, so $c_i$ stands at position $i+1$. Assume $|c_0|<1/4$ and put
\[
 B=\frac{g_{21}}{g_{11}},\qquad \mu_\infty=-\frac{2g_{12}}{g_{11}}=-\frac2{[c_j;c_{j-1},\ldots,c_0]}.
\]
Here $B\in p\Zp\setminus\{0\}$, since $[c_0;\ldots,c_j]$ has norm $|c_0|_p>1$.
\end{enumerate}
These valuation statements follow by backwards evaluation. In particular, $g_{11}g_{21}\ne0$ in both settings. The middle entry $\mu$ stands at an odd position in either case.

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:palindrome-closure}
Let $\mu$ be uncorrected.
\begin{enumerate}
\item In setting (E), assume $2c_0\in\Sigma_p$ and $D=\Phi(\mu)\in\Z$. Then the square root $\xi\equiv c_0\pmod p$ of $D$ has the expansion
\[
 \xi=[c_0;\overline{c_1,\ldots,c_j,\mu,c_j,\ldots,c_1,2c_0}\,].
\]
\item In setting (O), assume $D=1/\Phi(\mu)\in\Z$, with $\Phi(\mu)$ defined and nonzero. Then a square root $\eta\in p\Zp$ of $D$ has the expansion
\[
 \eta=[0;c_0,\overline{c_1,\ldots,c_j,\mu,c_j,\ldots,c_1,2c_0}\,].
\]
\end{enumerate}
In either case, if $|\mu|_p>|c_i|_p$ for all $0\le i\le j$, the minimal period is $2j+2$.
\end{proposition}

\begin{proof}
The word starting at $c_0$ is admissible at the prescribed starting index. Reversal preserves the parity of the entries, and the closing entry $2c_0$ is allowed by $2c_0\in\Sigma_p$ in (E) and $|2c_0|<1/2$ in (O). By Lemma~\ref{lem:real}, this word is the expansion of its limit $\gamma$. Let $\gamma_1$ be the complete quotient immediately following $c_0$. The complete quotient at the closing entry is $2c_0+1/\gamma_1=\gamma+c_0$. Thus \eqref{eq:pal} holds and $\gamma^2=\Phi(\mu)$.
In (E) we take $\xi=\gamma$. In (O), $|\gamma|_p=|c_0|_p>1$, so $\eta=1/\gamma\in p\Zp$ has initial partial quotient $0$ and the asserted expansion. The unique entry of largest $p$-adic norm proves minimality.
\end{proof}

For $p=3$, the closing entry $2c_0$ in setting (E) is not a digit. We replace it using the identity
\begin{equation}\label{eq:block}
 M(0)\begin{pmatrix}1&2\\0&1\end{pmatrix}M(1)M(\tfrac13)M(-1)M(-\tfrac13)
 =M(-\tfrac13)M(1)M(\tfrac23).
\end{equation}

\begin{proposition}\label{prop:close3}
Let $p=3$ and assume setting (E), with $c_0=1$, $j\ge4$ and $(c_1,c_2,c_3,c_4)=(1/3,-1,-1/3,-1)$. Let $\mu$ be uncorrected and $D=\Phi(\mu)\in\Z$. Then the square root $\xi\equiv1\pmod3$ of $D$ has the expansion
\[
 \xi=\Bigl[1;\frac13,-1,-\frac13,
 \overline{-1,c_5,\ldots,c_j,\mu,c_j,\ldots,c_1,-1,-\frac13,1,\frac23}\,\Bigr].
\]
If $|\mu|_3>|c_i|_3$ for all $0\le i\le j$, its minimal period is $2j+2$.
\end{proposition}

\begin{proof}
The displayed word is admissible. In particular, the corrected entry $2/3$ is followed by $-1$. Let its limit be $\xi$, with complete quotients $\xi_n$. The periodic tail begins at index $4$, so $\xi_{2j+6}=\xi_4$. Since $\xi=[1;1/3,-1,-1/3,\xi_4]$, identity \eqref{eq:block} gives
\[
 \xi_{2j+3}=[-1/3;1,2/3,\xi_4]=\frac1{\xi+2}.
\]
Consequently $\xi_{2j+2}=-1+1/\xi_{2j+3}=\xi+1$, which proves \eqref{eq:pal}. Lemma~\ref{lem:pal} yields $\xi^2=D$. The periodic word has length $2j+2$ and contains $\mu$ once, proving minimality under the stated norm condition.
\end{proof}

The value $\mu_\infty$ is the pole of $\Phi$ in (E) and of $1/\Phi$ in (O). The following deformation preserves integrality while making the middle entry small in the real absolute value and large in the $p$-adic one.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:family}
Assume setting (E) or (O), with $|\mu_\infty|<1/2$. Suppose that $\mu_0\in\Z[1/p]$ gives an integer $D_0=\Phi(\mu_0)$ in (E), or $D_0=1/\Phi(\mu_0)$ in (O), with $\Phi(\mu_0)$ defined and nonzero in the latter case. Write $n/d=A$ in (E) and $n/d=B$ in (O), in lowest terms with $d>0$. Let $o$ be the order of $p$ modulo $d^2$, with $o=1$ if $d=1$, and put
\begin{equation}\label{eq:family}
 D_t=\frac{n^2+p^{to}(d^2D_0-n^2)}{d^2},\qquad
 \mu_t=\mu_\infty+p^{-to}(\mu_0-\mu_\infty),\qquad t\ge1.
\end{equation}
For all sufficiently large $t$, the $D_t$ are distinct nonsquare integers, $\mu_t$ is uncorrected, and $|\mu_t|_p\to\infty$. Moreover, $\Phi(\mu_t)=D_t$ in (E) and $\Phi(\mu_t)=1/D_t$ in (O).
\end{proposition}

\begin{proof}
In (E), write $g_{21}=dw$ and $g_{11}=nw$, with $w\in\Z[1/p]$. Since
\[
 \delta=w(ng_{22}-dg_{12}),
\]
$w$ is a unit of $\Z[1/p]$, and $d\mu_\infty=-2g_{22}/w\in\Z[1/p]$. The same argument in (O), after exchanging the rows of $\Gamma$, gives $g_{11}=dw$ and $d\mu_\infty\in\Z[1/p]$. Also $p\nmid d$, because $A\in\Zp^\times$ and $B\in p\Zp$.

The congruence $p^{to}\equiv1\pmod{d^2}$ makes $D_t$ integral and gives
\[
 p^{to}\mu_t=\mu_0+(p^{to}-1)\mu_\infty\in\Z[1/p].
\]
Identities \eqref{eq:mob-E}--\eqref{eq:mob-O} prove the claimed relations between $D_t$ and $\mu_t$. They also show that $C=d^2D_0-n^2\ne0$ and $\mu_0\ne\mu_\infty$. Thus the $D_t$ are distinct, $\mu_t\to\mu_\infty$ in $\mathbb R$, and $|\mu_t|_p\to\infty$. A possible value $D_t=0$ in (O) is discarded.

If $D_t=y^2$ for an integer $y$, then $(dy-n)(dy+n)=Cp^{to}$. The two factors differ by $2n\ne0$. Put $r=v_p(2n)$. Once $v_p(C)+to>2r$, their valuations differ and the smaller one is $r$. The corresponding factor is therefore $\pm p^r$ times a divisor of the fixed prime-to-$p$ part of $C$. There are only finitely many possibilities for that factor and hence for the other one. Since $|Cp^{to}|\to\infty$, only finitely many $D_t$ are squares.
\end{proof}

\subsection{Infinite families with prescribed period length}
\subsubsection{The case \texorpdfstring{$p\ge5$ and $h\equiv2\pmod4$}{p>=5 and h=2 mod 4}}
Fix $\varepsilon\in\{-1,1\}$ and choose $r\ge1$ with $p^r>8$.
When $j=0$ and $c_0=1$, we have $\Phi(\mu)=1+2/\mu$.
With $\lambda=2\varepsilon p^{-r}$, Proposition~\ref{prop:palindrome-closure}(1) gives
\[
 \sqrt{1+\varepsilon p^r}=[1;\overline{\lambda,2}\,]
\]
for the root congruent to $1$ modulo $p$. The period is two. For
$\varepsilon=1$, an integral square root $z>0$ would be even, and
the coprime positive odd factors $z-1,z+1$ of $p^r$ would force
$z=2$ and $p^r=3$. For $\varepsilon=-1$ the radicand is negative.
The positive family is a special case of \cite[Lemma~2]{Br2}, where
Browkin attributes the sufficiency of the conditions to de Weger.
The corresponding family of convergent periodic words also appears
in \cite[Example~4.16(a)]{CMTV}.

For fixed $k\ge1$, take the prefix $c_0=1$, $c_{2i-1}=\lambda$,
$c_{2i}=2$ for $1\le i\le k$. The displayed expansion satisfies
\eqref{eq:pal} for this prefix with $\mu_0=\lambda$. Its entries from
positions $1$ to $4k+1$ form the required palindrome, and its complete
quotient at position $4k+2$ is $\sqrt{1+\varepsilon p^r}+1$.
Thus $D_0=1+\varepsilon p^r$ is an initial integer for
Proposition~\ref{prop:family}. As $r\to\infty$,
\[
 \Gamma=M(1)\bigl(M(\lambda)M(2)\bigr)^k
 \longrightarrow\begin{pmatrix}2k+1&1\\1&0\end{pmatrix}.
\]
Hence $A\to2k+1$ and $\mu_\infty\to0$. Choose $r$ large enough that
$|\mu_\infty|<1/2$ and $D_0-A^2$ has sign $\varepsilon$. Then
$D_t=A^2+p^{to}(D_0-A^2)$ has the same sign for all large $t$.
Propositions~\ref{prop:family} and~\ref{prop:palindrome-closure}(1) give infinitely
many nonsquare integers of each sign with minimal period $4k+2$.

\subsubsection{The case \texorpdfstring{$h\equiv0\pmod4$}{h=0 mod 4}}
Let $p$ be any odd prime. Fix $e\ge1$ with $p^e>4$, put $x=p^{-e}$ and $d=p^e+1$, and let $o$ be the order of $p$ modulo $d^2$.

\begin{proposition}\label{prop:h4}
For all sufficiently large integers $u$, put
\[
 D_u=\frac{p^{2e}(1-p^{uo})}{(p^e+1)^2},\qquad
 \mu_u=-\frac{2(p^{uo}+p^e)}{(p^e+1)p^{uo}}.
\]
Then $D_u$ is a negative integer, $\mu_u$ is uncorrected, and a square root of $D_u$ has the expansion
\[
 [0;x,\overline{1,\mu_u,1,2x}\,]
\]
with minimal period four.
\end{proposition}

\begin{proof}
The congruence $p^{uo}\equiv1\pmod{d^2}$ makes $D_u$ integral. Since $p^{uo}+p^e\equiv0\pmod d$, we also have $\mu_u\in\Z[1/p]$. As $u\to\infty$,
\[
 \mu_u\longrightarrow-\frac2{p^e+1},\qquad |\mu_u|_p=p^{uo-e}\longrightarrow\infty,
\]
so $\mu_u$ is uncorrected for large $u$. In setting (O), take $j=1$ and $(c_0,c_1)=(x,1)$. Then $\Gamma=\left(\begin{smallmatrix}1+x&x\\1&1\end{smallmatrix}\right)$, and direct substitution gives $1/\Phi(\mu_u)=D_u$. Proposition~\ref{prop:palindrome-closure}(2) gives the expansion and its minimal period.
\end{proof}

Murru, Romeo and Santilli gave a family of period four in \cite[Theorem~18 and Corollary~19]{MRS}. Their displayed word is admissible for $p\ge5$. At $p=3$ its odd entry $-1+3^{1-t}$, $t\ge2$, is corrected and must be followed by $1$. The next entry in their word is $-1$. Taking $p^e>4$ in Proposition~\ref{prop:h4} gives a family at this prime as well.

\begin{proposition}\label{prop:period-four-multiples}
For every $m,e\ge1$ with $p^e>4$, infinitely many negative integers
$D$ with $v_p(D)=2e$ have a square root whose Browkin~II expansion has
least preperiod two and least period $4m$.
\end{proposition}

\begin{proof}
The case $m=1$ is Proposition~\ref{prop:h4}. Let $m\ge2$ and let $\gamma_u=1/\sqrt{D_u}$, with the root chosen there. Its expansion from index $1$ has entries $a_1=x$, $a_n=1$ for even $n$, $a_n=\mu_u$ for $n\equiv3\pmod4$, and $a_n=2x$ for $n\equiv1\pmod4$, $n\ge5$. Use $(a_1,\ldots,a_{2m})$ as the prefix in setting (O), so $j=2m-1$.

For $1\le i\le2m-1$, the entries $a_{2m+1+i}$ and $a_{2m+1-i}$ coincide. If $i$ is odd both positions are even, and if $i$ is even they are congruent modulo four and exceed one. The complete quotient at position $4m+1$ equals $\gamma_u+x$. Thus \eqref{eq:pal} holds with middle entry $a_{2m+1}\in\{\mu_u,2x\}$, and $D_0=D_u$ is an initial integer for Proposition~\ref{prop:family}.

Put $r_i=[a_i;a_{i-1},\ldots,a_1]$, so $\mu_\infty=-2/r_{2m}$. Replacing $\mu_u$ by its real limit $-2x/(1+x)$ gives a sequence of period four,
\[
 r_1^{\infty}=x,\quad r_2^{\infty}=\frac{1+x}{x},\quad
 r_3^{\infty}=-\frac{x}{1+x},\quad r_4^{\infty}=-\frac1x.
\]
None of these values is zero, and $|2/r_{2m}^{\infty}|\le2x<1/2$. Each $r_i$ depends continuously on $\mu_u$ near its limit, so $|\mu_\infty|<1/2$ for sufficiently large $u$. Fix such a $u$. Propositions~\ref{prop:family} and~\ref{prop:palindrome-closure}(2) give infinitely many expansions of minimal period $2j+2=4m$. In \eqref{eq:family} we have $D_t=B^2+p^{to}(D_u-B^2)<0$, since $D_u<0$.
The first two digits $0,x$ give the root valuation $e$, and $x\ne2x$
gives least preperiod two. The same valuation and preperiod follow from
the displayed expansion in Proposition~\ref{prop:h4} when $m=1$.
\end{proof}

\subsubsection{The case \texorpdfstring{$p=3$ and $h=6$}{p=3 and h=6}}
\begin{proposition}
Let $p=3$, $k\ge1$, $q=(-3)^k$ and $D_k=(1-9q)/4$. Then $D_k$ is a nonsquare integer, and its square root $\xi\equiv1\pmod3$ has the expansion
\[
 \xi=[1;\overline{1/3,-1,1/q,1,-1/3,-1}\,]
\]
with minimal period six.
\end{proposition}

\begin{proof}
Since $q\equiv1\pmod4$, $D_k\in\Z$. It is negative for even $k$. For odd $k$, the equation $D_k=y^2$ would give $(2y-1)(2y+1)=3^{k+2}$ with coprime positive factors, which is impossible. The displayed word is admissible, so it is the expansion of its limit $\xi\equiv1\pmod3$. Its complete quotient at position $6$ is $\xi-2$, and direct substitution in
\[
 \xi=[1;1/3,-1,1/q,1,-1/3,\xi-2]
\]
gives $4\xi^2=1-9q$. For $k\ge2$, the entry $1/q$ has uniquely largest $3$-adic norm. For $k=1$, the minimal period is even, divides six, and is not two because $a_1=1/3\ne-1/3=a_3$.
\end{proof}

\subsubsection{The case \texorpdfstring{$p=3$, $h\equiv2\pmod4$ and $h\ge10$}{p=3, h=2 mod 4 and h>=10}}
For a prefix $(1;c_1,\ldots,c_j)$ in setting (E), put $K_i=K(c_1,\ldots,c_i)$ and $R_i=K_i/K_{i-1}=[c_i;c_{i-1},\ldots,c_1]$. Thus $g_{21}=K_j$, $g_{22}=K_{j-1}$ and $\mu_\infty=-2/R_j$. By the determinant argument in Proposition~\ref{prop:family}, the denominator of $A$ in lowest terms is the prime-to-$3$ part of $K_j$.

\begin{lemma}\label{lem:prefix3}
For every even $j\ge4$, the prefix
\[
 (1;1/3,-1,-1/3,-1,c_5,\ldots,c_j)
\]
can be chosen in setting \textup{(E)} with all odd entries uncorrected,
$K_j>0$, $R_j\ge5$, and the prime-to-$3$ part $d_j$ of $K_j$ a
positive power of $5$ or $7$.
\end{lemma}

\begin{proof}
For $j=4$ the continuants are $1/3,2/3,1/9,5/9$, so $d_4=R_4=5$.
Suppose the prefix has been chosen through $j$. Let $q$ be the prime
in $\{5,7\}$ that does not divide $d_j$. We seek positive integers
$a,\sigma$ for which $H=q^a/3^\sigma$ satisfies
\[
 H\equiv K_{j-1}\pmod{d_j\Z[1/3]},\qquad K_j<H<5K_j/4 .
\]
The determinant identity for consecutive continuants shows that
$K_{j-1}$ is a unit modulo $d_j$. The orders of $3$ modulo $5$ and $7$
are $4$ and $6$, and $v_5(3^4-1)=v_7(3^6-1)=1$. Hence $3$
generates the units modulo every power of either prime.
Put $o=\varphi(d_j)$ and choose $\sigma_0$ with
$3^{-\sigma_0}\equiv K_{j-1}\pmod{d_j\Z[1/3]}$.
The congruence for $H$ holds whenever $o\mid a$ and
$\sigma\equiv\sigma_0\pmod o$. Since $\log3/\log q$ is irrational,
the numbers $\sigma\log3$ for $\sigma$ in this progression are dense
modulo $o\log q$, even after deletion of any finite initial segment.
We can therefore satisfy the inequalities as well, with $\sigma$
arbitrarily large.

Set $y=H/K_j-1$, $c_{j+1}=y-1/R_j$ and $c_{j+2}=1$.
Then $0<y<1/4$. Since $K_j$ is $d_j$ times a unit of $\Z[1/3]$,
the congruence for $H$ gives
\[
 c_{j+1}=\frac{H-K_j-K_{j-1}}{K_j}\in\Z[1/3].
\]
For large $\sigma$ this digit has negative $3$-adic valuation.
Its real absolute value is less than $1/4$, so it is uncorrected.
The recurrences give $K_{j+1}=yK_j$, $K_{j+2}=H$ and
$R_{j+2}=1+1/y>5$. Thus $d_{j+2}=q^a$, which completes the induction.
\end{proof}

Fix $\varepsilon\in\{-1,1\}$ and take a prefix from
Lemma~\ref{lem:prefix3}, with $A=n/d$ in lowest terms.
As $3$ generates the units modulo $d^2$, there are arbitrarily large
$r$ with $3^r\equiv-\varepsilon n^2\pmod{d^2}$. Put
\[
 D_0=\frac{n^2+\varepsilon3^r}{d^2}.
\]
Write $g_{11}=nw$, $g_{21}=dw$, where $w$ is a unit of $\Z[1/3]$,
as in Proposition~\ref{prop:family}. Solving $\Phi(\mu_0)=D_0$ gives
\[
 \mu_0=\frac{2(D_0 g_{21}g_{22}-g_{11}g_{12})}
                  {g_{11}^2-D_0 g_{21}^2}
       =\frac{2(D_0d g_{22}-n g_{12})}{-\varepsilon w3^r}
        \in\Z[1/3].
\]
Indeed $g_{21}\mu_0+2g_{22}
=2\delta g_{11}/(g_{11}^2-D_0g_{21}^2)\ne0$.
Now $|\mu_\infty|=2/R_j\le2/5$. By Propositions~\ref{prop:family}
and~\ref{prop:close3}, the integers
$D_t=(n^2+\varepsilon3^{r+to})/d^2$ are nonsquares of sign
$\varepsilon$ and give minimal period $2j+2$ for all sufficiently
large $t$, where $o$ is the order of $3$ modulo $d^2$.

The displayed preperiods are minimal. In settings (E) and (O), extension one place to the left would identify $c_0$ with $2c_0$. In Proposition~\ref{prop:close3}, the entries at positions $3$ and $h+3$ are $-1/3$ and $2/3$, so the minimal preperiod is four. For period six, the initial entry $1$ differs from the last entry $-1$ of the period.

\subsection{Period two at \texorpdfstring{$p=3$}{p=3}}\label{subsec:three-two}
\begin{proposition}\label{prop:171}
Let $\rho\in\mathbb Q_3$ satisfy $\rho^2=19$ and $\rho\equiv1\pmod3$. The Browkin~II expansion of $3\rho$ is
\[
 3\rho=\left[0;-\frac23,1,\frac13,-1,\frac49,1,
                 \frac23,-1,-\frac79,\overline{1,\frac29}\right]
\]
with minimal preperiod ten and minimal period two.
\end{proposition}

\begin{proof}
The admissible periodic tail $z=[\overline{1,2/9}]$, started at an even index, satisfies
\[
 z=1+\frac1{2/9+1/z},\qquad 2z^2-2z-9=0,\qquad z\equiv1\pmod3.
\]
Thus $z=(1+\rho)/2$. The finite word at indices $1,\ldots,9$ in the displayed expansion is admissible. Its corrected entries $-2/3$, $2/3$ and $-7/9$ are followed respectively by $1$, $-1$ and $z\equiv1\pmod3$. Lemma~\ref{lem:real}(1) therefore realizes this prefix followed by $z$. Its value has norm greater than one, so taking its reciprocal supplies the initial partial quotient zero. Multiplication of the ten prefix matrices gives
\[
 [0;-2/3,1,1/3,-1,4/9,1,2/3,-1,-7/9,z]
 =\frac{3(1789z-657)}{25z+882}=6z-3=3\rho,
\]
where the second equality uses $2z^2-2z-9=0$. The period has length two, and $a_9=-7/9\ne2/9=a_{11}$ proves minimality of the preperiod.
\end{proof}

This completes the proof of Theorem~\ref{thm:periods}. The following results give restrictions for $(p,h)=(3,2)$ and distinguish the fields in the other cases.

\subsubsection{Restrictions on the exceptional period}
Let $L$ denote the minimal preperiod and let $F_0=0$, $F_1=1$,
$F_{i+2}=F_{i+1}+F_i$.

\begin{proposition}\label{prop:period-two-height}
Suppose that a square root of a nonsquare integer $D$ has period two for
Browkin~II at $p=3$. Then $D>0$, $L$ is even, and, after changing
the sign of the root if necessary, its period is $(1,x)$, where
\[
 x=\frac{2u}{3^k},\qquad D=3^{2e}D_\ast,\qquad
 D_\ast=u(u+2\cdot3^k),\qquad e\ge0,\quad 3\nmid u,\quad 0<u<3^k/4.
\]
Moreover,
\[
 3^e D_\ast\le 3^k F_{L+2}^{\,2}.
\]
\end{proposition}

\begin{proof}
For a complete quotient $z$ write $z'$ for its conjugate. Call an even
state regular when $v_3(z)=0<v_3(z')$, and an odd state regular when
$v_3(z)<0=v_3(z')$. To see that the next state is regular, observe that at an even
step $z'-a$ is a unit, and at an odd step $v_3(z'-a)=v_3(a)<0$.
For a unit initial square root, $z_1'=1/(-z_0-a_0)$ is a unit,
since $z_0\equiv a_0=\pm1\pmod3$. If $v_3(z_0)>0$, then
$a_0=0$ and $z_1'=-z_1$, so
$v_3(z_1'-a_1)=v_3(-2a_1-(z_1-a_1))=v_3(a_1)<0$.
Thus the first regular state occurs at index $1$ for a unit square root and at index $2$ otherwise. Every later state is regular, including both states on the cycle.

Negate the input if required to make the even periodic digit $1$.
Write $\alpha=1+1/\beta$ and $\beta=x+1/\alpha$ for the even and
odd cycle states. The only regular predecessor of $\beta$ is $\alpha$,
because its even digit $b=\pm1$ must satisfy
$b\equiv-1/\beta'\equiv1\pmod3$.
A regular odd predecessor of $\alpha$ has the form $y=a+1/\alpha$.
Then $a-x=y'-\beta'\in\mathbb Z[1/3]\cap\mathbb Z_3=\mathbb Z$,
and $|a|,|x|<1$. Since $\beta'\equiv-1\pmod3$, regularity excludes
$a-x=1$. The only possible external digit is therefore $a=x-1$,
which requires $x>0$. As a corrected positive digit must be followed
by $-1$, this $x$ is uncorrected and $0<x<1/2$.

Direct entry from the nonregular initial part is impossible. If the
first regular state is $z_1=\beta$, then $1/\beta=\alpha-1$
has trace $-1$ since $\alpha^2-\alpha-1/x=0$. Trace zero for
$z_0=a_0+1/\beta$ would require $a_0=1/2$. If the first regular
state is $z_2=\alpha$, then $1/\alpha$ has trace $-x$, so
$z_1=1/z_0=a_1+1/\alpha$ requires $a_1=x/2$ and
$D=4/[x(x+4)]$. Writing $x=m/T$ in lowest terms with $T=3^k$,
$k\ge1$, integrality would force $m(m+4T)\mid4$, since $3\nmid m$.
But $|m|<T$ gives $|m+4T|>3T>4$. This argument applies to both
signs of $x$. Thus first entry is at the even state $\alpha$ from
the external regular predecessor, so $L$ is even and $x>0$.
The even cycle state satisfies $\alpha^2-\alpha-1/x=0$. Its discriminant $1+4/x$ is positive. As the prefix matrix is invertible over $\Q$, we have $\Q(\sqrt D)=\Q(\alpha)$ and hence $D>0$.

Put $R=\mathbb Z[1/3]$. The form $Q(X,Y)=mX^2-mXY-TY^2$ is
primitive over $R$. For $\Gamma=M(a_0)\cdots M(a_{L-1})$, the form
$Q\circ\Gamma^{-1}$ vanishes at $(\sqrt D,1)$ and is therefore
$c(X^2-DY^2)$. Unimodularity over $R$ preserves the ideal generated
by the coefficients, giving $c\in R^\times$. The discriminants give
$4c^2D=m(m+4T)$, a $3$-adic unit, whence $c=\pm3^{-e}$ and
$e=v_3(D)/2\ge0$. Thus $4D=3^{2e}m(m+4T)$, which gives $m\equiv0\pmod2$. Writing $m=2u$ yields the asserted formula for $D$.

Every initial digit has real absolute value at most one, including the
corrected odd digits. Each inverse step $(v,w)\mapsto(w,v-a_iw)$
has its two absolute coordinates bounded componentwise by applying
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$ to
$(|v|,|w|)$. Hence the sum of the absolute coordinates of the second
column of $\Gamma^{-1}$ is at most $F_{L+2}$. The matrix of $Q$ has
coefficients bounded by $T$. Evaluating on that column gives
$3^e D_\ast=|cD|\le T F_{L+2}^2$.
\end{proof}

\begin{proposition}\label{prop:period-two-range}
With the notation of Proposition~\ref{prop:period-two-height},
$x>1/9$. If $k\ge5$, then also $x<5/18$.
\end{proposition}

\begin{proof}
Represent a regular state by its integral form $AZ^2-2BZ+C$ with
$B^2-AC=D_\ast$. At the even and odd cycle states these triples are
$(2u,u,-T)$ and $(T,u,-2u)$, respectively. They may be multiplied by
$-1$. Under a backward step with digit $a$ the new triple is
\begin{equation}\label{eq:b2-triple}
 (C,B+Ca,A+2Ba+Ca^2).
\end{equation}
Since $A^2(z-z')^2=4d$ is a $3$-adic unit, the valuations of $z,z'$ determine those of $A$ and $C=Azz'$. At an odd target, $3\mid A$ and both $B$ and $C$ are units. Its sole regular predecessor has even digit $b=\pm1$ congruent to $B/C\pmod3$, since the new constant coefficient must vanish modulo $3$.
At an even target, $A,B$ are units, $C=3^v c$ with $v>0$ and $3\nmid c$, and $z\equiv q\pmod3$, where $q\in\{-1,1\}$ represents $2B/A$. Any regular predecessor requires
$a\equiv-2B/C\pmod{\mathbb Z_3}$ by
$1/z+1/z'=2B/C$ and $a+1/z'\in\mathbb Z_3$.
Thus $a=r/3^v$, where $r\equiv-2B/c\pmod{3^v}$.
Keep the candidates with $0<|a|<1/2$ or
$1/2<|a|<1$ and $\operatorname{sgn}a=-q$, and require the last
entry in \eqref{eq:b2-triple} to be a $3$-adic unit. They also suffice because $z$ has digit $q$, its inverse is a unit, and
the odd correction rule is exactly the sign test above. The new coefficients are integers, since $Ca$ and $a(2B+Ca)$ are integral. For an odd predecessor $y=a+1/z$ we have $v_3(y)=-v$ and the new constant coefficient is $Cyy'$. It is a unit precisely when $y'$ is a unit. For an even predecessor the new even root is a unit and the congruence for $b$ gives positive valuation for its conjugate.

There are two possible initial boundaries. At an odd state reached
as $z_1$ from a unit square root, trace zero forces $a_0=-B/C=\pm1$.
The coefficient of $Z^2$ in the resulting form is $C$, so the
discriminant calculation in Proposition~\ref{prop:period-two-height}
gives $|B|=|C|=1$. At an even state reached as $z_2$ from a square
root with $e>0$, trace zero similarly forces $a_1=-B/C$. Taking a
reciprocal interchanges the two diagonal coefficients of
$(C,0,-D_\ast/C)$. Comparing them gives $|C|=3^e D_\ast$. In particular the
prime-to-$3$ part of $|C|$ is $D_\ast$.

We give the complete lists needed in the stated ranges. Set $t=T/9$,
$w=9x=2u/t$. If $x<1/9$, then $k\ge3$. For the upper range we assume $k\ge5$. Besides the two cycle states,
the backward path begins by the four digits $x-1,-1,-1/3,1$.
The following rows are consecutive triples after these digits.
\[
\begin{array}{c|rrr}
i&A&B&C\\\hline
1&-9t&9t-u&-9t+4u\\
2&-9t+4u&18t-5u&-6(6t-u)\\
3&-6(6t-u)&30t-7u&-25t+8u\\
4&-25t+8u&5t+u&-t
\end{array}
\]
At row $2$ the alternative $2/3$ gives new constant coefficient $-t$
and is excluded. At row $4$ one has $q=1$ and
$-2B/C=w+10$. The candidates are $a=w-j$, $j\in\mathbb Z$,
with $-1<w-j<1/2$. The new constant coefficient is
$-(j+5)^2t+2(j+14)u$, which is a unit exactly when
$j\not\equiv1\pmod3$.

For $0<w<1/2$ only $j=0$ survives. The path continues by $w,-1$,
giving rows $( -t,5t-u,-25t+28u)$ and
$(-25t+28u,30t-29u,-6(6t-5u))$. Here $q=-1$ and the uncorrected
candidate $1/3$ gives new constant $-3(3t-4u)$. The corrected
candidate $-2/3$ has the wrong sign. For $1/2<w<1$ no candidate
survives at row $4$. At the odd rows $1,3,5$ the displayed $|B|$
exceeds one, since $0<u<t/2$ (at row $5$, $u<t/4$). The odd
cycle state has $|C|=2u>1$. At even rows $2,4,6$ the prime-to-$3$
parts of $|C|$ are respectively $2(6t-u),1,2(6t-5u)$, all strictly
less than $D_\ast\ge2T$. The even cycle state likewise has prime-to-$3$
part one. Thus there is no initial boundary. The endpoints $x=1/18$
and $x=1/9$ are excluded by the reduced even numerator of $x$.

For $5/2<w<7/2$ only $j=3$ survives at row $4$. There is no candidate for $7/2<w<4$,
and only $j=5$ survives for $4<w<9/2$. The internal
thresholds are impossible in reduced denominator $3^k$ for $k\ge5$.
The remaining backward digits, starting at row $4$, and the
corresponding last coefficients are
\[
\begin{array}{c|c|l}
j&\text{digits}&\text{successive constant coefficients}\\\hline
3&(w-3,-1,4/9,-1)&
 -2(32t-17u),\ -9(9t-4u),\ -2(8t-5u),\ -169t+84u\\
5&(w-5,1,-5/9,1)&
 -2(50t-19u),\ -9(9t-4u),\ -25t+8u,\ -2(98t-39u)
\end{array}
\]
For verification, at row $6$ in both branches the uncorrected candidate
is $4/9$. In the first branch $-5/9$ has the wrong sign. In the second
branch $4/9$ gives the nonunit $-2(98t-39u)$ and $-5/9$ is legal.
At row $8$ the only sign-compatible candidates are respectively
$1/3,-1/3$, both yielding $-t/9$, a nonunit because $27\mid t$.
These modular tests follow directly from \eqref{eq:b2-triple}.

Inspection of the displayed constant coefficients gives $|C|<42T$
throughout, as $t=T/9$ and $u<T/4$. The same bound holds for $|A|$ since a
new leading coefficient is the old constant coefficient. But
$D_\ast>5T^2/18>42T+1$ for $T\ge243$. This excludes the boundary
$|C|=3^e D_\ast$. It also excludes the unit boundary $|C|=|B|=1$, which
would give $|A|=D_\ast-1$. The endpoint $5/18$ has even reduced
denominator. This proves the claim.
\end{proof}

\begin{corollary}\label{cor:preperiod-growth}
At $p=3$ only finitely many nonsquare integer radicands with
period two have preperiod bounded by any prescribed integer.
More precisely, every such radicand satisfies
\[
 3^{e+k}<9F_{L+2}^2,\qquad D<9F_{L+2}^4 .
\]
\end{corollary}
\begin{proof}
Write $T=3^k$. The lower bound for $x$ gives $u>T/18$ and $D_\ast>2Tu>T^2/9$.
Apply Proposition~\ref{prop:period-two-height}. This bounds $e$
and $k$ in terms of $L$. Multiplying the height bound by $3^e$
gives $D\le 3^e T F_{L+2}^2<9F_{L+2}^4$.
\end{proof}

\begin{proposition}\label{prop:browkin-two-small}
For $k\le6$ in Proposition~\ref{prop:period-two-height}, the only
radicands are $171$ and $13851$, both with $x=2/9$. Their minimal
preperiods are $10$ and $40$, respectively. In particular,
$1/9<x<5/18$ for all $k$, and any further radicand is at least
$548512$.
\end{proposition}

\begin{proof}[Computer-assisted proof]
For each $k=1,\ldots,6$ and each $u$ with $0<4u<3^k$ and $3\nmid u$, put $T=3^k$ and $D_\ast=u(u+2T)$. Discard $D_\ast$ if it is a square. Start a breadth-first search with the even and odd cycle triples $(2u,u,-T)$ and $(T,u,-2u)$, both at distance zero. Store each triple together with its parity, changing its common sign if necessary to make $A>0$. For fixed $D_\ast$, two proportional triples have proportionality factor $\pm1$, and the parity distinguishes the root by its valuation.

For odd $m$ write $\langle v\rangle_m$ for the integer in $(-m/2,m/2)$ representing $v$ modulo $m$. At each vertex $(A,B,C)$ form the following list of predecessor digits $r/m$.
\begin{enumerate}
\item At an odd vertex take $m=1$ and $r=\langle BC\rangle_3$.
\item At an even vertex put $m=3^{v_3(C)}$, $c=C/m$ and $q=\langle2BA\rangle_3$. Take $r_0=\langle-2Bc^{-1}\rangle_m$. Use $r=r_0$ and also $r=r_0-m\sgn r_0$ if this second numerator satisfies $rq<0$.
\end{enumerate}
For each candidate compute
\[
 B_1=B+(C/m)r,\qquad C_1=(B_1^2-D_\ast)/C .
\]
These integers give the triple $(C,B_1,C_1)$ in \eqref{eq:b2-triple}. At an even vertex discard the candidate if $3\mid C_1$. Normalize the remaining triples and add each unseen vertex of the opposite parity to the queue at distance one greater than the current distance. Continue until the queue is empty.

Test each vertex for an initial square root. At an odd vertex the condition $|B|=|C|=1$ is sufficient as well as necessary, since $a_0=-B/C=\pm1$ gives a square root of $D_\ast$. At an even vertex use $m,c,q$ as above. When $|c|=D_\ast$ and $c\mid B$, put $r=-B/c$. A boundary occurs precisely when $0<|r|<m$ and either $2|r|<m$ or $rq<0$. Then $a_1=r/m=-B/C$ is an admissible odd digit before the given state $z$, and $[0;a_1,z]^2=m^2d$. The forward algorithm determines the path to the cycle uniquely. A boundary at distance $n$ therefore gives minimal preperiod $n+1$ at an odd vertex and $n+2$ at an even one.

The resulting counts, summed over $u$ for each $k$, are
\[
\begin{array}{c|rrrrr}
 k&2&3&4&5&6\\\hline
 \text{parameters}&2&4&14&40&122\\
 \text{regular states}&94&926&1042&1732&14342\\
 \text{maximum distance}&40&206&116&144&624
\end{array}
\]
There are no parameters at $k=1$. The only boundaries occur for $(k,u)=(2,1)$, for which the graph has $88$ vertices. Both are even vertices. The normalized triples are $(25,38,57)$ at distance $8$ and $(254,-361,513)$ at distance $38$. They have $m=3$ and $m=27$, respectively. As $D_\ast=19$, this gives $171$ and $13851$ with the stated preperiods. The range for $x$ follows from Proposition~\ref{prop:period-two-range} and the finite enumeration. For every further radicand we have $k\ge7$ and $u>3^k/18$, whence $u\ge122$ and $D\ge122(122+2\cdot2187)=548512$.
\end{proof}

The necessary conditions for period two do not by themselves guarantee that period. For instance, the root $\rho$ of Proposition~\ref{prop:171} has the expansion
\[
 \rho=[1;1/9,-1,1/3,-1,-1/3,\overline{-1,-1/3,1,2/3}].
\]
The word satisfies the truncation rules in Lemma~\ref{lem:real}, and multiplication of its prefix and period matrices gives a square root of $19$ congruent to $1$ modulo $3$. Its least preperiod is six and its least period is four.

\subsection{Real and imaginary quadratic fields}
\begin{theorem}\label{thm:signed-fields}
Let $p$ be an odd prime and $h$ a positive even integer, with
$(p,h)\ne(3,2)$. For each prescribed sign there are infinitely many
nonsquare integers $D$ of that sign whose square roots in $\mathbb Q_p$
have minimal Browkin~II period $h$. For either sign the quadratic
fields $\mathbb Q(\sqrt D)$ can be chosen pairwise distinct.
\end{theorem}

\begin{proof}
Fix $\varepsilon\in\{1,-1\}$. First suppose $4\mid h$.
Choose $r\ge1$ with $y=p^r\ge5$, and put
\[
 P=y^2,\qquad d=y^2-y+1,\qquad x=d/P-1=-(y-1)/y^2.
\]
Then $0<|x|<1/5$, $|x|_p=P$ and $|2x|<1/2$.
As $d$ is odd and $p^{3r}=(y+1)d-1$, the binomial theorem gives
$p^{3rd}\equiv-1\pmod{d^2}$. Thus there are arbitrarily large $N$
with $p^N\equiv-\varepsilon\pmod{d^2}$. Put
\[
 D_N=\frac{P^2(1+\varepsilon p^N)}{d^2},\qquad
 \mu_N=-2+\frac{2P}{d}(1+\varepsilon p^{-N}).
\]
Then $D_N\in\mathbb Z$ and $\mu_N\in\mathbb Z[1/p]$, since
$d\mid p^N+\varepsilon$. For $N>2r$ we have
$|\mu_N|_p=p^{N-2r}$, while $\mu_N\to-2x/(1+x)$ in $\mathbb R$.
The limit has absolute value less than $1/2$, so $\mu_N$ is
uncorrected for large $N$.

For the prefix $(x,1)$ in setting~\textup{(O)}, put
$B=1/(1+x)=P/d$. Identity~\eqref{eq:mob-O} gives
\[
 \frac1{\Phi(\mu)}=B^2+\frac{2B^3}{\mu+2x/(1+x)}.
\]
In particular $1/\Phi(\mu_N)=D_N$, with $\Phi(\mu_N)$ finite and
nonzero for large $N$. Proposition~\ref{prop:palindrome-closure} gives a square
root $[0;x,\overline{1,\mu_N,1,2x}]$ of $D_N$ with minimal period
four. A negative $D_N$ is nonsquare. For $\varepsilon=1$, if
$1+p^N$ were a square, its square root $z$ would be an even integer
and the coprime positive factors $(z-1)(z+1)=p^N$ would give $p^N=3$.
Thus $D_N$ is also nonsquare in this case.

For $h=4m$, $m\ge2$, take the first $2m$ digits after the initial
zero as in the proof of Proposition~\ref{prop:period-four-multiples}.
The same reflection gives the palindrome with seed $D_N$, and the
reversed continuant ratios have the same four nonzero limits
$x,(1+x)/x,-x/(1+x),-1/x$. Here $|x|<1/5$ also gives
$|x/(1+x)|<1/4$, so $|\mu_\infty|<1/2$ for large $N$.
Moreover, $g_{11}=\prod_{i=1}^{2m}r_i$ has nonzero limit and
$g_{21}$ is a continuant in digits with finite limits. Thus
$B'=g_{21}/g_{11}$ stays bounded. Fix $N$ sufficiently large that
$D_N-(B')^2$ has sign $\varepsilon$. Equation~\eqref{eq:family} and
Proposition~\ref{prop:palindrome-closure}(2) now give infinitely many radicands
of this sign with minimal period $4m$.

For $h\equiv2\pmod4$ the preceding constructions already give
both signs. At $p=3$, $h=6$, they correspond to the two parities of
$k$ in $(1-9(-3)^k)/4$.

Finally, every constructed family has the form
$D=(n^2+Cp^s)/d^2$ for fixed nonzero integers $n,C,d$ and infinitely
many distinct positive exponents $s$. Fix a squarefree integer $f$
of the chosen sign. If $D=fz^2$, choose $j\in\{0,1,2\}$ with
$s\equiv j\pmod3$ and put $X=p^{(s-j)/3}$, $A=Cp^j$, $H=fd^2$.
Here $z\in\Z$, since $D$ is an integer and $f$ is its squarefree part. Thus $Hz^2=AX^3+n^2$, and the integers $(U,V)=(HAX,H^2Az)$ satisfy
\[
 V^2=U^3+H^3A^2n^2.
\]
For fixed $f$ and $j$ the constant term is a nonzero integer, so the cubic is nonsingular. By Siegel's theorem \cite[Corollary~IX.3.2.1]{SilvermanEC} the curve has only finitely many integral points. Distinct $s$ in the same residue class give distinct $U=HAp^{(s-j)/3}$. Thus only finitely many radicands in the family have squarefree part $f$.
\end{proof}

\section{Periodicity and approximation for quadratic irrationals}\label{sec:periodicity}
\subsection{Wang and Deng's fourth algorithm at \texorpdfstring{$p=5$}{p=5}}
Wang and Deng proved eventual periodicity for their fourth and fifth algorithms at $p=2,3$ and conjectured it at $p=5$ \cite[Section~3.3]{WD}. We prove their conjecture for the fourth algorithm and give a sharp bound for the denominators of its complete quotients.

A quadratic irrational in $\Q_5$ can be written as
\[
 \alpha=\frac{P+\sqrt D}{Q},\qquad P,Q,D\in\Z,\quad Q\ne0,\quad Q\mid D-P^2,
\]
with $D$ nonsquare and $\sqrt D\in\mathbb Z_5$. Indeed, after clearing denominators and scaling the radical, the substitution $(P,Q,\sqrt D)\mapsto(PQ,Q^2,Q\sqrt D)$ ensures the divisibility. If $a\in\Z[1/5]$ and $\alpha-a\in\mathbb Z_5$, then the next complete quotient has integral coordinates
\begin{equation}\label{eq:integral-step}
 P_1=aQ-P,\qquad Q_1=\frac{D-P_1^2}{Q},\qquad
 \frac1{\alpha-a}=\frac{P_1+\sqrt D}{Q_1}.
\end{equation}
To see this, $aQ=P+\sqrt D-Q(\alpha-a)$ lies in both $\Z[1/5]$ and $\mathbb Z_5$, and hence is integral. Expanding $Q_1$ gives membership in $\Z[1/5]$, while
$Q_1=(\alpha-a)(\sqrt D+P_1)$ gives membership in $\mathbb Z_5$. Nonsquareness excludes $Q_1=0$, and $Q_1\mid D-P_1^2$ follows from $D-P_1^2=QQ_1$.

For a quadratic irrational $\alpha=(P+\sqrt D)/Q\in\mathbb Q_5$, Wang and Deng \cite[Section~3]{WD} choose $\bar s(\alpha)$ from $s(\alpha)+5\mathbb Z$ and $\bar t(\alpha)$ from $t(\alpha)+\mathbb Z$, in each case closest to the half-trace $P/Q$. Fix a deterministic rule in case of a tie. Thus
\begin{align}
 &\alpha-\bar s(\alpha)\in5\mathbb Z_5,&
 &|P/Q-\bar s(\alpha)|\le5/2,\notag\\
 &\alpha-\bar t(\alpha)\in\mathbb Z_5,&
 &|P/Q-\bar t(\alpha)|\le1/2.\label{eq:wd-bounds}
\end{align}
Algorithm~4 starts with $b_0=\bar s(\alpha_0)$ and then uses
\[
 b_n=\begin{cases}
 \bar s(\alpha_n),&|\alpha_n|_5=1,\\
 \bar t(\alpha_n),&|\alpha_n|_5>1,
 \end{cases}\quad(n\ge1),\qquad
 \alpha_{n+1}=\frac1{\alpha_n-b_n}\quad(n\ge0).
\]
After the first step $|\alpha_n|_5\ge1$. Every $\bar s$-step is followed by a $\bar t$-step.

\begin{theorem}\label{thm:wd}
Every quadratic irrational in $\mathbb Q_5$ has an eventually periodic
expansion under Wang and Deng's Algorithm~4. In the integral normalization
\eqref{eq:integral-step}, put $d=|D|$ and
$H=\max\{|Q_0|,|Q_1|,4d+1\}$. Then
\[
 |Q_n|\le H\quad(n\ge0),\qquad
 |P_n|\le\sqrt{d+H^2}\quad(n\ge1).
\]
For all sufficiently large $n$, we have $|Q_n|\le4d+1$.
Equality in this last bound occurs on a periodic orbit for infinitely many $d$.
\end{theorem}

\begin{proof}
At a $\bar t$-index $n\ge1$, write
$M=|Q_n|$, $A=|P_{n+1}|$ and $N=|Q_{n+1}|$. Since
$|\alpha_n|_5>1$ and $P_n,\sqrt D$ are $5$-adically integral,
$5\mid Q_n$. In particular $M\ge5$. From the recurrence and the
nearest-integer rule,
\[
 2A\le M,\qquad MN=|A^2-D|,\qquad N\le M/4+d/M.
\]
If the next index is a $\bar t$-index, the next return has denominator of absolute value $N$.
Otherwise $\alpha_{n+1}$ is a unit. Its $\bar s$-coset is a nonzero
integer class modulo five. Put $B=|P_{n+2}|$ and $R=|Q_{n+2}|$.
We have $NR=|B^2-D|$ and $B\le5N/2$.

Suppose first that $M>2d$. Then $N\le M/4+d/M<M$. Since $MN>d$ and $D-A^2\le d$, we have $A^2-D=MN$. It follows that
\[
 M(2N-A)=-A(M-2A)-2D\le2d<M.
\]
Thus $2N\le A$ by integrality. Set $x=P_{n+1}/Q_{n+1}$, so
$|x|=A/N\ge2$. The $\bar s$-coset contains an integer $k$ with
the sign of $x$ and $1\le |k|\le4$. Hence
$|x-k|\le|x|$, strictly if $|x|>2$. The choice of the nearest representative gives $B\le A$,
strictly if $2N<A$. Since $A^2-D>d$, it follows that
$|B^2-D|\le A^2-D$, with strict inequality when $B<A$. In particular
$R\le M$. Equality can only occur if $2N=A$, in which case
$A(M-2A)=-2D=2d$. Both factors are positive integers, and
$2u+v\le2uv+1$ for $u,v\ge1$. Taking $u=A$ and $v=M-2A$
yields $M\le4d+1$. Thus every return to a $\bar t$-index decreases
the denominator strictly when $M>4d+1$.

Suppose now that $5\le M\le2d$. Then $d\ge4$, since neither
$3$ nor $-3$ is a square modulo five. By convexity on $[2,2d]$,
$N\le M/4+d/M\le(d+1)/2$. If $N=1$, the half-trace at the
intermediate step is an integer, so $B\le2$ and $R\le d+4\le4d+1$.
If $N\ge2$, then
\[
 R\le\frac{25N}{4}+\frac dN
 \le\frac{29d+25}{8}<4d+2.
\]
Thus $R\le4d+1$ by integrality. All estimates for $B,R$ apply
whenever that intermediate $\bar s$-step occurs.

Index one is a $\bar t$-index, and at most one $\bar s$-step lies
between consecutive $\bar t$-indices. The preceding bounds show that
the absolute values of the denominators at these indices eventually enter
$[1,4d+1]$ and stay there. They also bound every intermediate
denominator. The claimed estimate for $P_n$ follows from
$P_n^2=D-Q_{n-1}Q_n$. The bounded integral pairs form a finite set,
so the deterministic orbit is eventually periodic.

For sharpness let $k\ge1$, $M=5^k$ and $d=(M-1)/4$. Choose
$\rho\in\mathbb Z_5$ with $\rho^2=-d$ and $\rho\equiv2\pmod5$.
Such a root exists since $d\equiv1\pmod5$. For
$\alpha=(2d+\rho)/d$ the first digit is $4$, since
$\alpha\equiv4\pmod5$ and its half-trace is $2$. Equation
\eqref{eq:integral-step} gives $\alpha_1=(2d+\rho)/(-M)$.
The factorization $(2d-\rho)(2d+\rho)=dM$ gives
$v_5(2d-\rho)=k$, as $2d+\rho$ is a unit. Thus
$b=-4d/M=-1+5^{-k}$ is in the $\bar t$-coset of $\alpha_1$,
its distance to the half-trace is $2d/M<1/2$, and
$1/(\alpha_1-b)=\alpha$. The expansion is purely periodic of minimal
period two, with digits $4,b$ and denominators $d,-M$.
It is also an Algorithm~5 expansion. The primitive polynomial
$dX^2-4dX+M$ has discriminant $-4d$, so these examples use the stated
normalization without a common scaling factor.
\end{proof}

\subsection{Two sufficient conditions for the fifth algorithm}
Wang and Deng's Algorithm~5 takes $\bar s$ at even indices and
$\bar t$ at odd indices, regardless of the valuation of the input to
a step. Its full periodicity assertion at $p=5$ remains open.

\begin{corollary}\label{cor:wd5-unit}
If the odd remainders $\alpha_{2j+1}-\bar t(\alpha_{2j+1})$
are $5$-adic units for all sufficiently large $j$, the Algorithm~5
expansion of a quadratic irrational in $\mathbb Q_5$ is eventually periodic.
\end{corollary}

\begin{proof}
Every following even complete quotient is a unit. Starting at one of
these even indices, Algorithms~4 and~5 therefore make the same choices
when given the same deterministic tie rule. Apply Theorem~\ref{thm:wd}.
\end{proof}

For a different criterion, write
$e_n=|b_n-P_n/Q_n|$ for the real distance of the selected digit from
the half-trace. For a set $S$ of nonnegative integers write
$\overline d(S)=\limsup_{m\to\infty}|S\cap[0,m)|/m$.

\begin{proposition}\label{prop:wd5-density}
Let $p\ge5$ be an odd prime and consider a quadratic Algorithm~5
expansion in $\mathbb Q_p$. If the expansion is not eventually
periodic, then for every $0<c<1$,
\[
 \overline d\bigl(\{j\ge0:e_{2j+1}e_{2j+2}\le c\}\bigr)
 \le \frac{\log(p/4)}{\log((p/4)/c)}.
\]
In particular, for $p=5$, the expansion is eventually periodic if
the upper density of $\{j\ge0:e_{2j+1}\le1/4\}$ is greater
than $\log(5/4)/\log2$.
\end{proposition}

\begin{proof}
The normalization \eqref{eq:integral-step} and its proof apply to
every odd prime. If $|Q_n|\le H$ at infinitely many indices, then
$|P_{n+1}|\le pH/2$, since $e_n\le p/2$. The next denominator is
bounded by $|D|+(pH/2)^2$. Two of the resulting integral states
$(P_{n+1},Q_{n+1})$ coincide at indices of the same parity, forcing
eventual periodicity. Hence a nonperiodic orbit satisfies
$|Q_n|\to\infty$ and $|P_{n+1}|\to\infty$, the latter by
$P_{n+1}^2=D-Q_nQ_{n+1}$. After deleting a finite prefix we may
take logarithms in
\[
 \frac{|Q_{n+1}|}{|Q_n|}
 =e_n^2\left|1-\frac{D}{P_{n+1}^2}\right|.
\]
The logarithm of the last factor tends to zero. Summing over
successive odd--even pairs therefore shows that the lower limit of
the mean of $\log(e_{2j+1}e_{2j+2})$ is nonnegative. Here and below
a finite initial segment on which a logarithm is undefined is omitted.
Each pair product is at most $p/4$. If a fraction $f_m$ of the first
$m$ pairs has product at most $c$, the mean over the retained tail
is at most
$\log(p/4)-f_m\log((p/4)/c)+o(1)$. Taking the subsequence along
which $f_m$ attains its upper limit proves the inequality.
For $p=5$ an odd distance at most $1/4$ gives a pair product at most
$5/8$. Use $c=5/8$.
\end{proof}

\subsection{Growing blocks for the fifth algorithm}
\begin{proposition}\label{prop:wd-large-prime-blocks}
Let $p\ge5$ be prime. Put $h=1$ if $p=5$, and $h=0$ otherwise,
and set $a=p^{-h}$ and $D=1+4p^{2h+1}$. For every $L\ge1$ there
are infinitely many quadratic inputs of primitive polynomial
discriminant $4D$ whose Algorithm~5 expansions begin with exactly
$L$ full repetitions of $(-a,-a/p)$. With the fixed radical
$\sqrt D$ their initial denominators can be arbitrarily large, and
\[
 |Q_{n+2}|>\left(1+\frac{a(2+a)}p\right)^2|Q_n|
 \qquad (0\le n\le2L-1).
\]
For $p\ge7$ the same conclusions hold for Algorithm~4.
\end{proposition}

\begin{proof}
Choose $\rho^2=D$ in $\mathbb Z_p$ with $\rho\equiv-1\pmod p$.
For $p=5$, $22^2<501<23^2$. For $p\ge7$, $D=(2t+1)^2$ with
$t\ge0$ would give $p=t(t+1)$. Thus $D$ is nonsquare. Set
$w=(\rho-1)/(2p^h)$ and $z=w/p$. The relation $w(w+a)=p$
gives $1/(w+a)=z$ and $1/(z+a/p)=w$. The two residual valuations
are $h+1$ and $h$, respectively.

Put $\mu=\rho+1/(w-2)$. We have $v_p(w-2)=-h$. When $h=0$ this follows from
$w\equiv-1\pmod p$ and $p\ge7$. Choose arbitrarily large positive
integers $m$ with
$v_p(m-\mu)=(4h+2)L+2h+1$ and put
\[
 x=2+\frac1{m-\rho}=\frac{2q+m+\rho}{q},\qquad q=m^2-D.
\]
Since $w=2+1/(\mu-\rho)$ and both $m-\rho$ and $\mu-\rho$ have
valuation $h$, we get $v_p(x-w)=(4h+2)L+1$. The primitive polynomial
$qX^2-2(2q+m)X+4q+4m+1$ has discriminant $4D$. It is primitive because a common divisor
of its coefficients divides both $2m$ and $4m+1$.

Both real conjugates of $x$ lie in $I=(2,p/2-a)$ for large $m$.
The two-step map $F(y)=(y+a)/(1+a(y+a)/p)$ is increasing and
preserves $I$. Indeed $F(2)>2$ and $F(p/2-a)=p/(2+a)<p/2-a$,
both by $p>4+2a$. For $y\in I$ one has
\[
 y+a<p/2,\qquad \frac1{y+a}+\frac ap<\frac1{2+a}+\frac ap<\tfrac12.
\]
Thus the desired digits are strictly nearest to each half-trace provided
they have the required $p$-adic residues.

At the beginning of pair $j<L$ the discrepancy from $w$ has valuation
$(4h+2)(L-j)+1$. Inversion after $-a$ lowers this valuation by $2h+2$, since both
residuals have valuation $h+1$. The odd discrepancy still has
valuation at least $2h+1>h$. Inversion after $-a/p$ therefore lowers
it by $2h$, the two residuals having valuation $h$. This proves the
digit congruences and the induction. For $h=0$ the even states are
units and the odd ones have valuation $-1$, so Algorithm~4 makes the
same choices. At index $2L$ the discrepancy from $w$ has valuation
one and the next digit is still $-a$. At the ensuing odd index
the discrepancy from $z$ has valuation
$1-v_p(x_{2L}+a)-(h+1)<0$. Hence $-a/p$ is outside its
$\bar t$-coset, and the run ends.

A determinant-one map $(Ay+B)/(Cy+E)$ multiplies a fixed-radical
denominator by $(Cy+E)(Cy'+E)$, by the identity for the difference
of its two real conjugates. The bottom row of $F$ is
$(a/p,1+a^2/p)$, and its even arguments exceed $2$. The odd two-step
map is $(y+a/p)/(ay+1+a^2/p)$ and its odd arguments exceed $2/p$.
In both cases every factor exceeds $1+a(2+a)/p$, giving the claim.
\end{proof}

In particular, a bound of the form $|Q_{n+k}|<|Q_n|$ whenever $|Q_n|$ exceeds a fixed threshold fails for every fixed $k\ge1$. For even $k$ this follows from the proposition. For odd $k$ one also uses $|Q_1|/|Q_0|=(x+a)(x'+a)>(2+a)^2$ at the first step. This applies to Algorithm~5 at $p=5$ and to both algorithms at larger primes.

Growth is also possible with a fixed imaginary quadratic field. Choose
$s^2=-6$ with $s\equiv13\pmod{25}$, put $m=98+125k$ for $k\ge0$ and set
\begin{gather*}
 q=m^2+6,\quad P=2q+m,\quad M=4q+4m+1,\\
 x=(P+s)/q,\quad y=1/5+1/x,\quad z=1+1/y .
\end{gather*}
At $p=5$ the first three Algorithm~5 digits of $z$ are $1,1/5,-2/5$.
Indeed, $1/x=(P-s)/M$, $2/5<P/M<1/2$, and $x$ has $5$-adic
norm $5$, since $v_5(q)=1$ and $P+s\equiv1\pmod5$. Thus $y-1/5\in\mathbb Z_5$ and its half-trace differs
from $1/5$ by less than $1/2$. The half-trace of $1/y$ lies
between $0$ and $5/3$, by $1/5+P/M>3/5$ and the nonreal conjugate
pair. Also $1/y\in5\mathbb Z_5$. To see that $x+2/5\in5\mathbb Z_5$, observe that
its numerator $12q+5m+5s$ is divisible by $125$, while $v_5(5q)=2$.
Its real half-trace is $12/5+m/q<5/2$. Applying
\eqref{eq:integral-step} with radical $-25s$ gives absolute denominators
$25M$ and $144q+120m+25$ at indices one and three. Their ratio tends to
$36/25>1$ as $k\to\infty$.

\subsection{Yasutomi's simultaneous algorithm at \texorpdfstring{$p=3$}{p=3}}
Let $K$ be a real quadratic field with chosen embeddings into $\mathbb R$ and $\Qp$. Write $\alpha_\infty$ for the real image of $\alpha\in K$. Yasutomi's algorithm \cite[Definitions~1.1 and~1.2]{Yasutomi} chooses the $a_n\in\Z[1/p]$ closest to $(\alpha_n)_\infty$ subject to
\[
 \alpha_n-a_n\in p\Zp\quad(n\text{ even}),\qquad
 \alpha_n-a_n\in\Zp\quad(n\text{ odd}),
\]
and then uses \eqref{eq:step}. For odd $p$ these two sets of admissible digits are $s(\alpha_n)+p\Z$ and $t(\alpha_n)+\Z$. The congruence formulation also applies at $p=2$. The midpoint of two consecutive representatives is rational, so the nearest representative is unique. Yasutomi proved periodicity and real convergence at $p=2$ and conjectured eventual periodicity for the primes $3\le p\le23$ \cite[Corollaries~3.14 and~3.20, Conjecture~5.2]{Yasutomi}.

\begin{theorem}\label{thm:yasutomi}
For $p=3$, the above algorithm is eventually periodic for every $\alpha\in K\setminus\mathbb Q$. The real limit of its convergents is $\alpha_\infty$.
\end{theorem}

\begin{proof}
For $n\ge1$, put $r_n=1/\alpha_n$, and let $x_n,y_n$ be its two real conjugates, with $x_n$ corresponding to the chosen embedding. The recurrence is
\begin{equation}\label{eq:remainder}
 r_{n+1}=\frac1{r_n}-a_n.
\end{equation}
The nearest-representative rule gives
\[
 |x_n|<\begin{cases}1/2,&n\text{ even},\\3/2,&n\text{ odd},\end{cases}
 \qquad
 |r_n|_3\le\begin{cases}1,&n\text{ even},\\1/3,&n\text{ odd}.
 \end{cases}
\]

First we bound the real separation $\delta_n=|x_n-y_n|$ away from zero. By \eqref{eq:remainder},
\[
 \delta_{n+1}=\frac{\delta_n}{|x_ny_n|}.
\]
If $|x_n|\le A$, then $|y_n|\le A+\delta_n$, and hence
\[
 \delta_{n+1}\ge f_A(\delta_n),\qquad
 f_A(t)=\frac{t}{A(A+t)}.
\]
These functions are increasing on $t>0$. For even $n$, composition yields
\[
 \delta_{n+2}\ge \frac{16\delta_n}{3(14\delta_n+3)}
 \ge\min(\delta_n,1/6).
\]
For odd $n$, it similarly gives
\[
 \delta_{n+2}\ge\frac{16\delta_n}{14\delta_n+9}
 \ge\min(\delta_n,1/2).
\]
Consequently
\begin{equation}\label{eq:delta-lower}
 \delta_n\ge\delta_*:=\min(\delta_1,\delta_2,1/6)>0
 \qquad(n\ge1).
\end{equation}

Next let $u_n,v_n$ be the two $3$-adic conjugates of $r_n$, with $u_n=r_n$. We show that eventually
\begin{equation}\label{eq:p-separation}
 |v_n|_3>1\quad(n\text{ even}),\qquad
 |v_n|_3\ge1\quad(n\text{ odd}).
\end{equation}
Once this pattern holds at one index, it persists. At an odd index, $|a_n|_3=|1/u_n|_3>1$, while $|1/v_n|_3\le1$, so the next conjugate has norm greater than one. At an even index, $|a_n|_3=|1/u_n|_3\ge1$, while $|1/v_n|_3<1$, so the next conjugate has norm at least one.

If the pattern never occurred, both $u_n$ and $v_n$ would have norm at most $1/3$ at odd indices and at most one at even indices. Iterating
\[
 u_n-v_n=-u_nv_n(u_{n+1}-v_{n+1})
\]
would give $|u_1-v_1|_3\le3^{-N}$ after $N$ steps, since the terminal difference is bounded by one. This contradicts $u_1\ne v_1$. Thus \eqref{eq:p-separation} holds eventually. In particular $|u_n-v_n|_3\ge1$ from some index onwards.

Choose an integral quadratic polynomial $F_1$ for $r_1$, and define $F_n(X)=A_nX^2+B_nX+C_n$ recursively by
\[
 F_{n+1}(X)=(X+a_n)^2F_n\!\left(\frac1{X+a_n}\right).
\]
The coefficients of every $F_n$ lie in $\mathbb Z[1/3]$. Its roots are the conjugates of $r_n$, and the substitutions preserve the discriminant $\Delta>0$. Also $A_{n+1}=C_n$.
By \eqref{eq:delta-lower},
\[
 |A_n|=\frac{\sqrt\Delta}{\delta_n}\le\frac{\sqrt\Delta}{\delta_*}.
\]
By eventual $3$-adic separation,
\[
 v_3(A_n)=\frac12v_3(\Delta)-v_3(u_n-v_n)
 \ge\frac12v_3(\Delta).
\]
Since $\Delta$ is a positive integer, the last inequality and $A_n\in\mathbb Z[1/3]$ imply $A_n\in\mathbb Z$ for all sufficiently large $n$. The real bound therefore leaves only finitely many possible values of $A_n$. The same holds for $C_n=A_{n+1}$ and then for $B_n$, since $B_n^2=\Delta+4A_nC_n$. There are only finitely many transported polynomials and hence finitely many possible $r_n$. Repetition at indices of the same parity gives periodicity, and taking reciprocals gives the same conclusion for the original complete quotients.

For real convergence, choose $n\ge1$ and an even integer $h$ such that $\alpha_{k+h}=\alpha_k$ for all $k\ge n$, and put $T=M(a_n)\cdots M(a_{n+h-1})$. Then $((\alpha_n)_\infty,1)^T$ is an eigenvector with eigenvalue
\[
 \lambda=\prod_{j=1}^{h}(\alpha_{n+j})_\infty,
 \qquad |\lambda|>(4/3)^{h/2}>1,
\]
by the real bounds on $x_{n+j}=1/(\alpha_{n+j})_\infty$. Since $\det T=1$, the other eigenvalue is $\lambda^{-1}$, with eigenvector $((\alpha_n')_\infty,1)^T$. For each residue class of indices modulo $h$, the numerator--denominator vectors of the convergents of the periodic tail have the form $T^kv$ with a fixed nonzero rational vector $v$. Such a vector cannot lie in the second eigenspace, whose slope is irrational. The first eigencomponent therefore dominates as $k\to\infty$, and the ratios converge to $(\alpha_n)_\infty$. Applying the fixed matrix of the preperiod gives convergence to $\alpha_\infty$. Its denominator is nonzero at the irrational point $(\alpha_n)_\infty$.
\end{proof}

\begin{corollary}\label{cor:yas-period-bound}
Let $\Delta$ be the discriminant of an integral quadratic polynomial for $r_1$ in the proof of Theorem~\ref{thm:yasutomi}, and put $D=\Delta/3^{v_3(\Delta)}$. The least even period $h$ of the complete quotients satisfies
\[
 h\le 8\!\sum_{\substack{B\in\Z,\ |B|<7\sqrt D\\B^2\equiv D\pmod4}}
       \tau\!\left(\frac{|B^2-D|}{4}\right)
 \ll_{\epsilon}D^{1/2+\epsilon}\qquad(\epsilon>0),
\]
where $\tau$ denotes the divisor function.
\end{corollary}
\begin{proof}
The integer $v_3(\Delta)=2d$ is even since the two roots lie in $\Q_3$. The integer $D$ is nonsquare, since $\Delta=3^{2d}D$ is the discriminant of an irreducible quadratic. In the eventually periodic part of the orbit, the minimum real conjugate separation at even indices exceeds $1/6$. Indeed, the even two-step bound in the proof of Theorem~\ref{thm:yasutomi} is strict and its increasing right-hand side is at least its argument for arguments at most $1/6$. Applying it to a predecessor of a point of minimum separation proves the assertion. At odd indices the corresponding minimum exceeds $1/2$.

For sufficiently large $n$, the same proof gives $v_3(A_n),v_3(C_n)\ge d$, and $B_n^2=\Delta+4A_nC_n$ then gives $v_3(B_n)\ge d$. Dividing each of these polynomials by $3^d$ gives integral coefficients of discriminant $D$. At even indices in the period, write these coefficients as $A,B,C$. The separation estimates and $C_n=A_{n+1}$ give
\[
 |A|<6\sqrt D,\qquad |C|<2\sqrt D,\qquad |B|<7\sqrt D.
\]
For each $B$ in the sum there are at most $2\tau(|B^2-D|/4)$ signed factorizations $AC=(B^2-D)/4$, and each polynomial has two roots. The even positions in a minimal even cycle are distinct. Multiplying their number by two proves the displayed bound. In that sum $|B^2-D|/4<12D$ for the terms arising from the orbit, and all terms displayed are $O(D)$. The standard divisor bound $\tau(m)\ll_\epsilon m^\epsilon$ finishes the proof.
\end{proof}

\subsubsection{The real conjugate at larger primes}

\begin{lemma}\label{lem:yas-unit}
Let $K$ be a real quadratic field with fixed embeddings into $\mathbb R$ and $\Qp$. Every open interval in $\mathbb R_{>0}$ contains real images of norm-one units $u\in\mathcal O_K[1/p]^\times$ with $v_p(u)$ arbitrarily negative.
\end{lemma}
\begin{proof}
The chosen $p$-adic embedding determines one of the two distinct primes $\mathfrak p,\mathfrak p'$ above $p$. By finiteness of the ideal class group, take $m>0$ and $\pi$ with $(\pi)=\mathfrak p^m$. Writing primes for field conjugation, $\eta=(\pi'/\pi)^2$ is a positive norm-one unit in $\mathcal O_K[1/p]$ with $v_p(\eta)=-2m$. Choose an ordinary norm-one unit $\epsilon$ with $\epsilon_\infty>1$ by the real quadratic unit theorem. The ratio $\log\eta_\infty/\log\epsilon_\infty$ is irrational, since otherwise a nonzero power of $\eta$ would equal a power of $\epsilon$, contradicting their valuations. The positive iterates of the corresponding irrational rotation are dense, as is every tail. Thus $\eta^j\epsilon^k$ lies in the prescribed real interval for arbitrarily large $j>0$ and suitable integers $k$.
\end{proof}

\begin{theorem}\label{thm:yas-other-embedding}
For each prime $p\ge5$ and each real quadratic field $K$ with chosen real and $p$-adic embeddings, Yasutomi's alternating algorithm admits infinitely many $\alpha\in K$ with a purely periodic expansion of least period two whose convergents tend in $\mathbb R$ to the other real conjugate of $\alpha$.
\end{theorem}
\begin{proof}
Choose a unit $u$ as in Lemma~\ref{lem:yas-unit} with
\[
 \frac{2p}{2p+1}<u_\infty<1-\frac2{p^2},\qquad v_p(u)<-2.
\]
The interval is nonempty because $p^2>4p+2$. Put
\[
 x=p^2(1-u),\quad y=u/x,\quad b=-p^{-2},\quad
 a=-p^2(u+u^{-1}-2).
\]
The trace $u+u^{-1}$ belongs to $\Z[1/p]$. Direct substitution gives
\[
 x=a+1/y,\qquad y=b+1/x,\qquad v_p(x)=2+v_p(u)<0,
 \qquad v_p(y)=-2.
\]
Our interval gives $x_\infty>2$ and $y_\infty>2/p$. At the even step $x-a=1/y$ belongs to $p\Zp$ and has real absolute value $<p/2$. At the odd step $y-b=1/x$ belongs to $\Zp$ and has real absolute value $<1/2$. These two strict inequalities characterize the required nearest representatives, so the complete quotients alternate between $x$ and $y$. They are distinct because $y_\infty=u_\infty/x_\infty<1/2$. The digits are distinct because $a=b$ would give $x=y$ from $x=(u-1)/b$, $y=(u-1)/a$.

The eigenvalue of $M(a)M(b)$ on $(x,1)^T$ is $xy=u$. Its absolute value is $<1$ in the chosen real embedding and $>1$ in the selected $p$-adic embedding. The attracting real slope is therefore the conjugate $x'=p^2(1-u^{-1})$, which is negative. Both projective subsequences of convergents approach $x'$, since their initial vectors have rational slope and the repelling slope is irrational. Taking $v_p(u)$ arbitrarily negative makes the inputs $x$ distinct.
\end{proof}

For example, let $p\ge5$. The positive root $x$ of $X^2+p^{-1}X-p=0$, embedded $p$-adically as the root of valuation $-1$, has successive complete quotients $x,x/p$ and digits $-1/p,-1/p^2$. Indeed, $x+1/p=p/x$, $x>2$, and $x/p+1/p^2=1/x$.
The period matrix has eigenvalue $x^2/p=1-x/p^2<1$ at the positive real root,
so the convergents tend to the other real root.
The integer $1+4p^3$ is nonsquare, since a square would give two consecutive coprime positive integers with product $p^3$, forcing that product to be $2$. The polynomial $pX^2+X-p^2$ has a root of valuation $2$ by Hensel's lemma and the other has valuation $-1$. Together with the $p=2$ convergence theorem of \cite[Corollary~3.14]{Yasutomi}, the preceding examples show that $p=3$ is the largest prime for which convergence to the selected real embedding holds for every real quadratic input. The eventual periodicity in \cite[Conjecture~5.2]{Yasutomi} remains open at $p=5,7,11,13,17,19,23$.

\subsection{Yasutomi's sign algorithm}

In a separate algorithm \cite[formula~(1.1)]{YasuSign}, Yasutomi uses the ordinary, nonnegative truncation $\lfloor\cdot\rfloor_p$.
Here $\lfloor u\rfloor_p$ is the unique $c\in\Z[1/p]\cap[0,p)$
for which $u-c\in p\Zp$. With chosen embeddings of a real quadratic field $K$ into $\mathbb R$ and $\Qp$, put
\[
 \varepsilon_n=\sgn((\alpha_n)_\infty),\qquad
 b_n=\varepsilon_n\lfloor\varepsilon_n\alpha_n\rfloor_p,\qquad
 \alpha_{n+1}=1/(\alpha_n-b_n).
\]
Write $\beta_n=\varepsilon_n\alpha_n$, $x_n=(\beta_n)_\infty$ and $c_n=\lfloor\beta_n\rfloor_p$. For $n\ge1$ we have $v_p(\beta_n)=v_p(c_n)<0$ and $0<c_n<p$. A change of sign occurs precisely when $x_n<c_n$ and then $\beta_{n+1}=1/(c_n-\beta_n)$. Yasutomi conjectures eventual periodicity for every real quadratic input at $p=2,3$, with real convergence to one of its two conjugates. His numerical tables give examples of both limits at each prime \cite[Tables~1 and~2 and Conjecture~3.1(1),(2)]{YasuSign}.

\begin{theorem}\label{thm:yas-sign-tail}
For a quadratic irrational input, if the signs $\varepsilon_n$ alternate at every sufficiently late step, then $c_n>2$ at infinitely many indices. At $p=2$ every quadratic irrational has infinitely many indices with $\varepsilon_{n+1}=\varepsilon_n$.
\end{theorem}
\begin{proof}
Suppose that all late steps change sign and have $c_n\le2$. Equality is impossible since $v_p(c_n)<0$. On this tail $0<x_n<c_n<2$ and $x_{n+1}>1/(2-x_n)$. All $x_n$ on the tail lie below one. Indeed, $x_n=1$ would give $x_{n+1}>1$, and as long as $1<x_n<2$ the positive quantities $1/(x_n-1)$ would decrease by more than one at every step. Put $e_n=1-x_n$ and $g_n=2-c_n$. Since $x_{n+1}<1$, we have $0<g_n<e_n$ and
\[
 e_{n+1}=\frac{e_n-g_n}{1+e_n-g_n}<\frac{e_n}{1+e_n}.
\]
It follows that $e_n\to0$, hence $c_n\to2$ from below. The digits in $(0,2)$ of bounded $p$-power denominator form a finite set, so $-v_p(\beta_n)\to\infty$.

Write $\beta_n=(B_n+s)/K_n$ with $s^2=D>0$ a fixed nonsquare integer and $B_n,K_n\in\Z$, $K_n\mid D-B_n^2$. Such initial coordinates are obtained from $(B+s)/K$ by replacing $(B,K,s)$ with $(BK,K^2,Ks)$. On our tail the recurrence is
\[
 B_{n+1}=c_nK_n-B_n,\qquad K_{n+1}=(B_{n+1}^2-D)/K_n.
\]
The first new coordinate is integral since $c_nK_n=B_n+s-K_n(\beta_n-c_n)$ belongs to $\Z[1/p]\cap\Zp$. The second belongs to $\Z[1/p]$ by expansion and equals $(c_n-\beta_n)(s+B_{n+1})\in\Zp$. It again divides $D-B_{n+1}^2$.
Since $v_p(K_n)\ge-v_p(\beta_n)$, we have $|K_n|\to\infty$. From $x_n\to1$ it follows that $|B_n|\to\infty$. Since $K_nK_{n+1}=B_{n+1}^2-D>0$ eventually, the sign of $K_n$ is eventually constant, and we may choose $K_n>0$ by changing the signs of $B_n,K_n,s$ together.

For either $z_n=K_n-B_n$ or $z_n=B_{n+1}-K_n$, we have $K_n\mid z_n^2-D$. Both quantities exceed $s_\infty$ by $x_n<1$ and $c_n-x_n=1/x_{n+1}>1$, respectively. Each $z_n$ tends to $+\infty$. Indeed, a bounded subsequence would contain a fixed integer $z$ and force $K_n\mid z^2-D\ne0$ on that subsequence. Thus eventually both real images of $1-\beta_n$ and of $c_n-1-\beta_n$ are positive. In both embeddings the latter is strictly smaller because $c_n<2$. With $N$ the field norm, the quantities
\[
 H_n=K_n N(1-\beta_n)=\frac{(K_n-B_n)^2-D}{K_n}
\]
are then positive integers. The identity $K_{n+1}=K_nN(c_n-\beta_n)$ gives
\[
 H_{n+1}=K_nN(c_n-1-\beta_n)<K_nN(1-\beta_n)=H_n.
\]
This contradiction proves the theorem.
\end{proof}

\begin{proposition}\label{prop:yas-sign-sharp}
For every odd $p$ and every real quadratic field $K$ embedded in $\Qp$, there are infinitely many inputs in $K$ for which the sign algorithm gives a pure period $c,-c$ with $2<c<p$. The values of $c$ can approach $2$. Either real conjugate can occur as the limit of the convergents.
\end{proposition}
\begin{proof}
Choose $u$ from Lemma~\ref{lem:yas-unit} with $v_p(u)<0$ and $u_\infty>0$ arbitrarily close to one. Then $c=u+u^{-1}\in\Z[1/p]$ satisfies $2<c<p$. Since $u-c=-1/u\in p\Zp$, its ordinary digit is $c$. The complete quotients are $u,-u,u,\ldots$, and the digits are $c,-c,c,\ldots$. The period matrix on $(u,1)^T$ has eigenvalue $-u^2$. The attracting real slope is $u_\infty$ if $u_\infty>1$ and $u_\infty^{-1}$ if $u_\infty<1$. The unit lemma allows either choice with arbitrarily negative valuation.
\end{proof}

\begin{proposition}\label{prop:yas-sign-two-embeddings}
In every real quadratic field embedded in $\Q_2$, each of the two alternatives for the real limit of Yasutomi's sign algorithm is attained by infinitely many inputs of least period six.
\end{proposition}
\begin{proof}
Take a unit $u$ as in Lemma~\ref{lem:yas-unit} with $99/100<u_\infty<101/100$, $u_\infty\ne1$ and $v_2(u)<-4$. Put
\[
 b=3/2,\quad c=5/8,\quad a=34-16(u+u^{-1}),\qquad
 x=24-16u,\quad z=c+1/x,\quad y=b-1/z.
\]
The trace of $u$ belongs to $\Z[1/2]$ and $3/2<a<2$. We have $7<x_\infty<9$, hence $z_\infty>5/8+1/9>2/3$ and $y_\infty>0$. As $bc-1=-1/16$, the relations
\[
 (bc-1)x+b=u,\qquad xyz=u,\qquad
 x-1/y=(u+u^{-1}-b-c)/(bc-1)=a
\]
follow directly. Also $v_2(x)=4+v_2(u)<0$, $v_2(z)=-3$ and $v_2(y)=-1$. Thus $x-a=1/y$, $y-b=-1/z$ and $z-c=1/x$ belong to $2\mathbb Z_2$. Their real signs give the successive complete quotients $x,y,-z,-x,-y,z,x$. The corresponding digits $a,b,-c,-a,-b,c$ are distinct, so their least period is six. The period eigenvalue on $(x,1)^T$ is $-u^2$. The attracting real slope is $x_\infty$ for $u_\infty>1$ and the other conjugate $(24-16u^{-1})_\infty$ for $u_\infty<1$. In either interval the valuation of $u$ may be chosen arbitrarily negative.
\end{proof}

There is no uniform bound on the length of consecutive sign changes at $p=2$, even within a fixed quadratic field.
\begin{proposition}\label{prop:yas-long-block}
For every real quadratic $K\subset\Q_2$ and every $L\ge1$, some irrational input has $L$ initial sign changes with a single common normalized digit.
\end{proposition}
\begin{proof}
Write $K=\Q(\sqrt d)$ with squarefree $d>0$ and choose the sign of $\sqrt d$ positive at the real place. Take an integer $M>L+4$ sufficiently large that $\epsilon\sqrt d<2^{-M-1}$, where $\epsilon=2^M/(2^{3M}+1)$. Put $g=2^{-M}$, $c=2-g$, $\beta_L=1-g+\epsilon\sqrt d$, and recursively set $\beta_j=c-1/\beta_{j+1}$. For $e_j=1-(\beta_j)_\infty$ we have $g/2<e_L<g$ and $e_j=g+e_{j+1}/(1-e_{j+1})$. Backward induction gives $0<e_j\le(2^{L-j+1}-1)g<1/2$. Thus all real $\beta_j$ are positive and less than one. At the other place $v_2(\beta_L)=-M$ and induction gives $v_2(\beta_j)=-M$, $\beta_j-c=-1/\beta_{j+1}\in2\Z_2$. These identities select $c$ at every indicated step. Invertibility of the rational fractional linear transformations ensures that $\beta_0$ is irrational in $K$.
\end{proof}

There is a simple necessary condition for a nonperiodic orbit in
Yasutomi's Conjecture~3.1(3). In addition to the selected real embedding,
fix the $p$-adic square root $s$ throughout. Write
$\beta_n=(B_n+s)/K_n$ in the integral coordinates used in the proof of Theorem~\ref{thm:yas-sign-tail}
and let $\eta_n=\varepsilon_n\varepsilon_{n+1}$. At an arbitrary step,
\[
 B_{n+1}=c_nK_n-B_n,\qquad
 K_{n+1}=\eta_n(D-B_{n+1}^2)/K_n.
\]
The same argument proves integrality for either sign. Bounded $B_n$
implies bounded $K_n$ by $|K_{n-1}K_n|=|D-B_n^2|$, and bounded $K_n$
implies bounded $B_n$ by the same equality. In either case some
$(B_n,K_n,\varepsilon_n)$ repeats. Conversely a periodic orbit has
bounded coordinates, since the coordinate of the fixed irrational
$s$ determines $K_n$ uniquely. In particular a nonperiodic orbit has
unbounded $|K_n|$, equivalently its two real images approach each other
along a subsequence. If there are only finitely many sign changes, its
normalized tail is a Ruban expansion whose chosen real image is positive
at every step. The tail is therefore periodic by the sufficient condition in \cite[Theorem~6.5]{CVZ}. Constructing a nonperiodic orbit in every admissible field
for $p>3$ remains open.

\subsubsection{Approximation on a periodic orbit}
Yasutomi obtained upper bounds with exponents adding to two for his alternating algorithm at $p=2$ \cite[Corollary~3.25]{Yasutomi}. For another family of periodic continued fractions, Barbero, Cerruti and
Murru~\cite{BCM} express the $p$-adic convergence rate in terms of the
eigenvalues of a period matrix. For each of Yasutomi's two algorithms,
the two eigenvalues determine the orders of both approximation errors.

\begin{proposition}\label{prop:yas-rates}
For either of Yasutomi's algorithms, suppose that the complete quotients of a real quadratic irrational $\alpha\in\Qp$ are eventually periodic. In the alternating algorithm take a period of even length. If $p_n/q_n$ are the convergents in lowest integer terms, there is a $\xi\in\{\alpha_\infty,(\alpha')_\infty\}$ and there are $\gamma_\infty,\gamma_p>0$ with $\gamma_\infty+\gamma_p=2$ such that
\[
 |\xi-p_n/q_n|\asymp |q_n|^{-\gamma_\infty},\qquad
 |\alpha-p_n/q_n|_p\asymp |q_n|^{-\gamma_p}.
\]
At $p=3$ in Theorem~\ref{thm:yasutomi}, $\xi$ is the selected real image. The implied constants depend on the orbit.
\end{proposition}
\begin{proof}
Let $T$ be the product of the matrices $M(a)$ over one period, starting after the first complete quotient. The periodic complete quotient and its conjugate give two eigenlines of quadratic irrational slope, and $\det T=\pm1$. On the selected $p$-adic eigenline its eigenvalue is the product of the complete quotients following the successive digits. Write $P$ for its $p$-adic norm. We have $P>1$. For the sign algorithm every factor has norm $>1$. For the alternating algorithm the factors have norm at least one and every second factor has norm $>1$. The two real eigenvalues have distinct absolute values. Otherwise their ratio would be $1$ or $-1$, as their eigenlines are real and distinct, and $T^2$ would be scalar, contradicting the $p$-adic eigenvalue norms. Let $R>1$ be the larger real eigenvalue modulus.

Write the unscaled continuants as $(A_n,B_n)$. On each residue class modulo the period $h$, their column equals $U T^k w$ for $n=n_0+kh$, a fixed rational matrix $U$ of determinant $\pm1$ and a nonzero rational vector $w$. Both eigencomponents of $w$ are nonzero. The two eigenlines transported by $U$ have finite, irrational slopes, so their second coordinates are nonzero. Diagonalization at the real and $p$-adic places therefore gives, for all sufficiently large $k$,
\[
 |B_n|\asymp R^k,\quad |B_n|_p\asymp P^k,\quad
 |\xi-A_n/B_n|\asymp R^{-2k},\quad
 |\alpha-A_n/B_n|_p\asymp P^{-2k},
\]
where $\xi$ is the real slope of the transported expanding eigenline. The two error estimates follow by taking a determinant with the expanding eigenvector and dividing by the second coordinate. The unimodular continuant identity shows that the column $(A_n,B_n)$ generates the unit ideal of $\Z[1/p]$. Multiplication by $\max(|A_n|_p,|B_n|_p)$ thus gives a primitive integral column. Since $A_n/B_n\to\alpha\ne0$ in $\Qp$, this factor eventually equals $|B_n|_p\max(1,|\alpha|_p)$. Consequently $|q_n|\asymp(RP)^k$. Choosing
\[
 \gamma_\infty=\frac{2\log R}{\log R+\log P},\qquad
 \gamma_p=\frac{2\log P}{\log R+\log P}
\]
proves the assertion on each of the finitely many residue classes.
\end{proof}

\begin{proposition}\label{prop:yas-unit-constants}
Let $K$ be a real quadratic field embedded in $\Qp$ such that
$\mathcal O_K[1/p]^\times$ contains a unit of norm $-1$. For every $C>0$
the sign algorithm has a fixed point $\alpha\in K$ whose convergents
$p_n/q_n$ in lowest terms satisfy
\[
 \lim_{n\to\infty}q_n^2\,|\alpha_\infty-p_n/q_n|\,
                  |\alpha-p_n/q_n|_p>C.
\]
Such a field exists for every prime $p$. Even with $K$ and $p$ fixed,
the product of the two constants in the upper bounds of
Proposition~\ref{prop:yas-rates} is unbounded as the fixed point varies.
\end{proposition}
\begin{proof}
Choose a unit $\theta\in\mathcal O_K[1/p]^\times$ of norm $-1$,
changing its sign if necessary so that $\theta_\infty>0$.
By Lemma~\ref{lem:yas-unit} there are norm-one units $v$ for which
$\alpha=\theta v$ satisfies $1<\lambda:=\alpha_\infty<3/2$ and
$M:=|\alpha|_p$ is arbitrarily large. Take $M>1$.
Since $\alpha'=-1/\alpha$, the trace $c=\alpha-1/\alpha$ belongs
to $\Z[1/p]$, with $0<c=\lambda-\lambda^{-1}<1$ and $|c|_p=M$.
Thus $c$ is the ordinary $p$-adic digit of $\alpha$ and
$1/(\alpha-c)=\alpha$. In particular the sign algorithm fixes $\alpha$.

Put $S_0=0$, $S_1=1$ and $S_{m+1}=cS_m+S_{m-1}$.
The convergent with $m\ge1$ digits is $r_m=S_{m+1}/S_m$.
Induction gives $|S_m|_p=M^{m-1}$, so multiplying the two entries by
$M^m$ gives an integral column whose first entry is prime to $p$.
The unimodular continuant identity rules out a common prime divisor
different from $p$. The reduced denominator is therefore $q_m=M^mS_m$.
For either root $z$ of $X^2-cX-1$ we have
$S_{m+1}-zS_m=(-1/z)^m$. Hence
\[
 |r_m-\lambda|=\frac{\lambda^{-m}}{S_m},\qquad
 |r_m-\alpha|_p=M^{-(2m-1)}.
\]
The formula $S_m=(\lambda^m-(-1/\lambda)^m)/(\lambda+\lambda^{-1})$
now gives
\[
 \lim_{m\to\infty}q_m^2\,|r_m-\lambda|\,|r_m-\alpha|_p
  =\frac{M}{\lambda+\lambda^{-1}}>\frac{2M}{5}.
\]
Since the two exponents in Proposition~\ref{prop:yas-rates} sum to two,
the product of the two upper-bound constants is at least this limit.

For each $p$ one may take $K=\Q(\sqrt{1+4p^2})$ and take $\theta$ to
be the positive root of $X^2-p^{-1}X-1$. The integer $1+4p^2$ lies
strictly between $(2p)^2$ and $(2p+1)^2$, and Hensel's lemma at $Y=1$
for $Y^2-Y-p^2$, with $Y=p\theta$, gives an embedding in $\Qp$.
The polynomial for $\theta$ shows that it is a unit of norm $-1$
in $\mathcal O_K[1/p]$.
\end{proof}

Universal eventual periodicity for the sign algorithm at $p=2,3$ remains open. Proposition~\ref{prop:yas-rates} gives the real convergence asserted in \cite[Conjecture~3.1(1),(2)]{YasuSign} whenever the orbit is eventually periodic.

\section{Real approximation for Ruban's and Schneider's algorithms}\label{sec:ruban}

This section allows $p=2$. In Ruban's algorithm~\cite{Ruban70}, the partial quotient at $x$ is the unique
$a\in\mathbb Z[1/p]\cap[0,p)$ such that $x-a\in p\mathbb Z_p$.
Capuano, Veneziano and Zannier proved that the Ruban expansion of every
quadratic irrational has a finite real limit
\cite[Proposition~4.5]{CVZ}. They conjectured that this limit is
transcendental whenever the expansion is nonperiodic
\cite[Section~4.2]{CVZ}. For Schneider's expansions~\cite{Schneider70} of quadratic $p$-adic
units, Pejkovi\'c proved a real error bound of order $n^{-2}$
\cite[Theorem~2.3]{PejSchReal}. As in that argument, a quadratic form
controls the lengths of the intervals between consecutive convergents.
For Ruban expansions, counting its possible middle coefficients gives
the following bound.

\begin{theorem}\label{thm:ruban-rate}
Let $\alpha\in\mathbb Q_p$ be quadratic over $\mathbb Q$, let
$r_n=[a_0;\ldots,a_{n-1}]$, and let $\xi$ be the real limit of its
Ruban expansion. For all $n\ge2$,
\[
             |r_n-\xi|\ll_{\alpha,p} n^{-3}.
\]
If $\xi$ is a zero of the minimal polynomial of $\alpha$, the bound
can be replaced by $O_{\alpha,p}(\theta^n)$ for some $0<\theta<1$.
\end{theorem}

\begin{proof}
Use the indexing of \cite{CVZ}, with $w_0=(1,0)$, $w_1=(a_0,1)$,
$w_n=(p_n,q_n)$ and $w_{n+1}=a_n w_n+w_{n-1}$. Thus
$r_n=p_n/q_n$, and $|\det(w_n,w_{n-1})|=1$. Put
$e_0=\max(0,-v_p(\alpha))$, $e_j=-v_p(a_j)\ge1$ for $j\ge1$,
and $s_n=\sum_{j=0}^{n-1}e_j$. If $a_0\ne0$, then
$e_0=-v_p(a_0)$. The recurrence gives $v_p(q_n)=e_0-s_n$ for $n\ge1$.
It also gives $v_p(p_n)=-s_n$ when $a_0\ne0$. When $a_0=0$ we have
$e_0=0$, $p_1=0$, $p_2=1$ and $v_p(p_n)=e_1-s_n$ for $n\ge2$.
In either recurrence the term containing the newest digit has strictly
smaller valuation once both preceding terms are nonzero.
The complete-quotient identity gives
\[
 v_p(p_n-\alpha q_n)=s_{n+1}-e_0 .
\]
In its denominator $q_n\alpha_n+q_{n-1}$, the first term dominates
because $v_p(\alpha_n)=-e_n$.

Let $f(X)=aX^2+bX+c$ be the primitive integral minimal polynomial,
$F(X,Y)=aX^2+bXY+cY^2$, $\Delta=b^2-4ac$, and
$d=v_p(a(\alpha-\alpha'))=v_p(\Delta)/2$. The discriminant is
a nonzero nonsquare integer with a square root $s=a(\alpha-\alpha')$
in $\mathbb Z_p$. Put $U_n=F(w_n)$ and
$V_n=F(w_n+w_{n-1})-U_n-U_{n-1}$. Since $r_n\to\alpha$ in
$\mathbb Q_p$, we have $v_p(p_n-\alpha' q_n)=e_0-s_n+
v_p(\alpha-\alpha')$ for large $n$. Factoring $F$ gives
\begin{equation}\label{eq:ruban-forms}
 v_p(U_n)=e_n+d,\qquad
 V_n^2-\Delta=4U_n U_{n-1},\qquad
 V_{n+1}-V_n=2a_nU_n .
\end{equation}
The second identity is invariance of the discriminant under the
basis $(w_n,w_{n-1})$. The last follows by bilinearity. The numbers
$U_n$ belong to $\mathbb Z[1/p]$ and are eventually nonzero integers.
For all large $n$, $V_n$ is integral since it is rational and $V_n^2$ is integral.

Put $T_n=q_nq_{n-1}$ and $L_n=T_{n+1}-T_n=a_nq_n^2$.
The intervals with endpoints $r_n,r_{n+1}$ are nested and have lengths
$1/T_{n+1}$. Their endpoints stay bounded, and $|r_n-\xi|\le1/T_{n+1}$. Since $p^{e_n}a_n$ is a positive integer,
\begin{equation}\label{eq:ruban-growth}
 L_n|f(r_n)|=a_n|U_n|\ge p^d
\end{equation}
for all large $n$. Since $f$ is bounded on these intervals, $T_n\gg n$. If $f(\xi)=0$, then
$|f(r_n)|\ll1/T_{n+1}$, so $L_n\gg T_{n+1}$ and $T_n$ grows at
least exponentially.

Suppose $f(\xi)\ne0$. The $U_n$ eventually have one sign, and the
integers $V_n$ are then strictly monotone by \eqref{eq:ruban-forms}.
Also $|V_n|\ll T_n$ by bilinearity and boundedness of the $r_n$.
In particular,
$v_p(V_n^2-\Delta)=v_p(4)+2d+e_n+e_{n-1}$ for large $n$.
Fix a dyadic interval $H\le T_n<2H$, $H\ge2$, and put
$k=\lfloor(2/3)\log_p H\rfloor$. For indices in this interval with
$v_p(V_n^2-\Delta)\le k$,
\[
 L_n L_{n-1}=a_n a_{n-1} T_n^2
        \ge p^{-e_n-e_{n-1}} T_n^2\gg H^{4/3}.
\]
Their two adjacent increments have sum $\gg H^{2/3}$. Apart from
the first and last index in the interval, the total of these sums is
at most $2H$, since every increment is counted at most twice.
This accounts for $O(H^{1/3})$ indices.

For each of the remaining indices, one of $V_n-s,V_n+s$ has
valuation at most $v_p(2s)$. The other has valuation at least
$k+1-v_p(2s)$. Thus all the integers $V_n$ in question lie in at
most two residue classes modulo $p^{k+1-v_p(2s)}$ for $H$ sufficiently
large. Each class contributes $O(1+H p^{-k})=O(H^{1/3})$ integers
of size $O(H)$. Strict monotonicity counts each at most once.
Summing the bound for the dyadic intervals through $T_n$ gives
$n\ll T_n^{1/3}$. This proves the theorem.
\end{proof}

The condition that $\xi$ be a real image of $\alpha$ is equivalent to
eventual periodicity. An eventually periodic expansion converges to a
real image of $\alpha$ by \cite[Theorem~6.5]{CVZ}.
Conversely, suppose $\xi=\sigma(\alpha)$ for a real embedding
$\sigma$. For $j\ge1$ the Ruban convergents of $\alpha_j$ have a finite
real limit $\xi_j\ge a_j>0$ by \cite[Proposition~4.5]{CVZ}. Put
$\xi_0=\xi$. Taking limits gives $\xi_j=a_j+1/\xi_{j+1}$ for $j\ge0$.
Thus $\xi_j=\sigma(\alpha_j)$ for every $j$, and $\xi_0>0$ as well.
The positivity criterion in \cite[Theorem~6.5]{CVZ} gives eventual
periodicity.

\begin{proposition}\label{prop:ruban-jumps}
With the preceding notation, let $Q_n=p^{s_n}q_n$ be the reduced
positive denominator of $r_n$. The following two conditions are
equivalent. If they hold, then $\xi$ is transcendental.
\[
 \limsup_{n\to\infty}\frac{\log Q_{n+1}}{\log Q_n}>1,
 \qquad
 \limsup_{n\to\infty}\frac{e_n}{s_n}>0 .
\]
\end{proposition}
\begin{proof}
The integers $P_n=p^{s_n}p_n$ and $Q_n$ are coprime. Any common
prime divides the determinant of the two scaled consecutive columns,
whose absolute value is a power of $p$. If $a_0\ne0$, then $P_n$ is a
$p$-adic unit. If $a_0=0$, then $Q_n$ is a $p$-adic unit.
The interval bound and $v_p(Q_n)=e_0$ give
\[
 |P_n-\xi Q_n|\,Q_n\,|P_n-\alpha Q_n|_p\,|Q_n|_p
      \le Q_n/Q_{n+1}.
\]
Indeed $v_p(P_n-\alpha Q_n)=s_n+s_{n+1}-e_0$ and
$|P_n-\xi Q_n|Q_n\le Q_n^2/(q_nq_{n+1})$.
If $\xi$ were algebraic, the $p$-adic Subspace Theorem
\cite{SchlickeweiReal}, with the forms $X-\xi Y,Y$ at infinity and
$X-\alpha Y,Y$ at $p$, would exclude any fixed power saving in
$Q_n$ along infinitely many indices. Indeed the height of $(P_n,Q_n)$
is comparable to $Q_n$, and finitely many rational lines contain
only finitely many primitive vectors. Thus the first condition
implies transcendence.

The integers $Q_n$ increase strictly from index two. Boundedness
of the positive digits gives $q_n\ll(p+1)^n$, while the two parity
subsequences of $q_n$ are bounded below. Hence $\log Q_n\asymp s_n$.
Writing $b_n=p^{e_n}a_n$ gives
\[
 Q_{n+1}=b_nQ_n+p^{e_n+e_{n-1}}Q_{n-1},\qquad 1\le b_n<p^{e_n+1}.
\]
If $e_n=o(s_n)$, then $\log(Q_{n+1}/Q_n)\le
(e_n+e_{n-1}+1)\log p+\log 2=o(s_n)$.
Conversely, if $\log Q_{n+1}/\log Q_n\to1$, the second term in
the recurrence gives $(e_n+e_{n-1})\log p\le
\log Q_{n+1}-\log Q_{n-1}=o(\log Q_n)$. This proves the equivalence.
\end{proof}

There is no known implication here from nonperiodicity to either
growth condition. For instance, \eqref{eq:ruban-forms} gives
$p^{e_n+d}\le q_n^2|f(r_n)|$. Thus if $\log q_n=o(n)$, then
$e_n=o(s_n)$ even on a nonperiodic orbit.

The same counting argument improves the real error bound of Pejkovi\'c for Schneider's algorithm.

\begin{corollary}\label{cor:schneider-cubic}
Let $p$ be a prime and let $\alpha\in\Zp^\times$ be quadratic over
$\mathbb Q$. If $R_n/S_n$ is its $n$th Schneider convergent and $L$ is
the real limit, then $|R_n/S_n-L|\ll_{\alpha,p}n^{-3}$ for $n\ge1$.
\end{corollary}
\begin{proof}
Use the integral polynomials $F_n(X)=A_nX^2+B_nX+C_n$ from the proof
of \cite[Theorem~2.3]{PejSchReal}. If $F_0(L)=0$, that proof gives
exponential decay. Otherwise choose the common sign so that $A_n>0$
eventually. Write $1\le b_n<p$ for the partial denominators and
$p^{a_n}$, $a_n\ge1$, for the partial numerators. The common
discriminant is $D=s^2$ with $s=2A_0\alpha+B_0\in\Zp\setminus\{0\}$. With
$J_n=B_{n+1}-B_n=2b_nA_n$, the identity $B_n^2-D=4p^{a_n}A_nA_{n-1}$
gives, for large $n$,
\[
 J_nJ_{n-1}=b_nb_{n-1}p^{-a_n}(B_n^2-D)
       \ge p^{-v_p(B_n^2-D)}(B_n^2-D).
\]
The integers $B_n$ eventually increase strictly to infinity. For
$H\le B_n<2H$, put $k=\lfloor(2/3)\log_p H\rfloor$. If
$v_p(B_n^2-D)\le k$, then $J_n+J_{n-1}\gg H^{2/3}$. The remaining
$B_n$ lie in at most two residue classes modulo $p^{k+1-v_p(2s)}$ for
large $H$. As in Theorem~\ref{thm:ruban-rate}, summing the adjacent
increments gives $O(H^{1/3})$ indices of the first kind, and strict
increase gives $O(1+Hp^{-k})$ of the second. Dyadic summation yields $B_n\gg n^3$. Put
$\Delta_n=|R_n/S_n-R_{n-1}/S_{n-1}|$.
By \cite[(2.10)]{PejSchReal},
$\Delta_n^{-1}-\Delta_{n-1}^{-1}\gg b_nA_n=J_n/2$ for all large $n$.
Summing gives $\Delta_n^{-1}\gg B_{n+1}\gg n^3$.
Since all partial numerators and denominators are positive,
$L$ lies between $R_{n-1}/S_{n-1}$ and $R_n/S_n$.
Hence $|L-R_n/S_n|\le\Delta_n$.
\end{proof}

\section{Real conjugates and the rate of convergence}\label{sec:romeo-det}

Fix an odd prime $p$ and use Browkin~I, Browkin~II or the alternating
algorithm of Murru and Romeo \cite[(5)]{MR24}, numbered (12)
in \cite{RomeoReal}. Here and in the next section,
$[a_0;\ldots,a_n]=A_n/B_n$ denotes the convergent with its continuant
denominator, so that $B_{-1}=0$, $B_0=1$, and
$B_n=a_nB_{n-1}+B_{n-2}$. The three algorithms use, respectively,
$s$ at every step, $s,t$ alternately with Browkin's correction at the odd
steps, and $s,t$ alternately without the correction.

\begin{theorem}\label{thm:romeo-rate}
Let $x\in\Qp$ be real quadratic, and let $z_+,z_-$ be its two real
images. For each of the three algorithms, eventual periodicity is
equivalent to exponential real convergence of $A_n/B_n$ to one of
$z_+,z_-$. More precisely, on every nonperiodic orbit there are
constants $c_x,C_x>0$ such that, for all sufficiently large $n$ and
both signs,
\[
 \left|A_n/B_n-z_\pm\right|\ge c_x(n+2)^{-C_x}.
\]
In particular, suppose that for one real conjugate $z$ there is a
subsequence $n_k\to\infty$ such that
$n_k^M|A_{n_k}/B_{n_k}-z|\to0$ for every $M>0$. Then the expansion is
eventually periodic. On a nonperiodic orbit for which $A_n/B_n\to z$
for one of the two conjugates, the ratio of successive errors tends to
one.
\end{theorem}

Romeo proved that an eventually periodic expansion converges to a real
conjugate and conjectured the converse
\cite[Proposition~1 and Conjectures~2 and~17]{RomeoReal}.
Explicit nonperiodic Browkin~I examples are known for $p=7,11$
\cite[Theorem~1]{PejBrowkinExamples}, and such examples occur in
infinitely many distinct real quadratic fields for every $p\ge7$
\cite[Theorem~1]{PejNonperiodic}. We prove the lower bound by counting
the integral quadratic forms visited by the orbit.

\begin{lemma}\label{lem:romeo-forms}
There are a fixed nonsquare integer $D>0$, a choice $s_0^2=D$ in $\Qp$,
and, for all sufficiently large $n$, integers $u_n,v_n$ with $v_n\ne0$
such that the complete quotient $x_n=(u_n+s_0)/v_n$ satisfies
\[
 u_{n+1}=a_nv_n-u_n,\qquad
 v_{n+1}=(D-u_{n+1}^2)/v_n,\qquad v_n\mid D-u_n^2 .
\]
If the orbit is nonperiodic, each pair $(u_n,v_n)$ occurs at most twice
and $|u_n|\to\infty$.
\end{lemma}
\begin{proof}
For Browkin~I the recurrences and the periodicity criterion in terms of
$u_n$ appear in \cite[(9) and Proposition~4.1]{CMT}. We give an
argument that also covers the two alternating algorithms.
Start with an integral quadratic form $F_0(X,Y)$ having root $x$ and
discriminant $D$. Transport it by
$F_{n+1}(X,Y)=-F_n(a_nX+Y,X)$. Its coefficients
$h_n,k_n,l_n$ lie in $\Z[1/p]$, its discriminant remains $D$, and
its roots are $x_n$ and its field conjugate $x_n'$.
All three algorithms have $|a_j|_p\ge1$ for $j\ge1$,
$|a_1|_p>1$, and $|a_ja_{j+1}|_p>1$ for $j\ge1$.
The truncations also give $|x_j|_p=|a_j|_p$ for $j\ge1$.
Thus the continuant recurrence gives
$|B_j|_p=\prod_{i=1}^j|a_i|_p$ by strict ultrametric dominance.
In particular $|B_j|_p\to\infty$. The complete-quotient identity gives
$|x-A_j/B_j|_p=(|B_j|_p^2|x_{j+1}|_p)^{-1}$ for $j\ge1$, so the
convergents tend to $x$ in $\Qp$.
Inverting the prefix at $x'$ gives
\[
 x'_n=-\frac{A_{n-2}-x'B_{n-2}}{A_{n-1}-x'B_{n-1}}.
\]
Since $A_j/B_j\to x\ne x'$ in $\Qp$, for all large $n$ this shows
$|x'_n|_p=|a_{n-1}|_p^{-1}\le1$ and $|x'_n|_p<|x_n|_p$.
Consequently $|x_n-x'_n|_p=|x_n|_p\ge1$. The discriminant identity
gives $|h_n|_p=|s_0|_p/|x_n|_p$. The sum and product of the roots
then give $|k_n|_p,|l_n|_p\le |s_0|_p\le1$. Thus all three
coefficients are integers from this point on.

Set $u_n=-k_n$ and $v_n=2h_n$, choosing the sign of $s_0$ so that
$x_n=(u_n+s_0)/v_n$ at the first index under consideration. Indeed
$u_{n+1}=a_nv_n-u_n$ and $v_nv_{n+1}=D-u_{n+1}^2$ by the
transformation of forms. Thus $1/(x_n-a_n)=(u_{n+1}+s_0)/v_{n+1}$,
which preserves the choice of $s_0$, while
$D-u_n^2=-4h_nl_n$ gives the divisibility. A repeated triple
$(u_n,v_n,n\bmod2)$ gives the same complete quotient at the same
phase and hence an eventual period. For a fixed $u$ the integer $v$ is
a signed divisor of $D-u^2\ne0$. This proves the final assertions.
\end{proof}

\begin{proposition}\label{prop:romeo-series}
Suppose the orbit is nonperiodic, and label $z_+,z_-$ so that $s_0$
has real images $\sqrt D,-\sqrt D$, respectively. With
$q_n=A_n/B_n$ and $R_n=(q_n-z_+)/(q_n-z_-)$, there is $N$ such that
$R_n$ has constant sign for $n\ge N$ and
\[
 \log|R_n|+2\sqrt D\sum_{j=N}^{n+1}u_j^{-1}
       \quad\hbox{has a finite limit.}
\]
Thus $q_n$ tends to $z_+$ or $z_-$ precisely when the partial sums
of the displayed series tend to $+\infty$ or $-\infty$, respectively.
The convergents have a projective real limit precisely when these sums
have a limit in $[-\infty,+\infty]$. In the finite-sum case the
limit differs from both conjugates and is finite unless $R_n\to1$.
\end{proposition}
\begin{proof}
Write the finite-tail identity at the two real embeddings as
$(A_n-z_\pm B_n)x_{n+1}^\pm=-(A_{n-1}-z_\pm B_{n-1})$.
Division yields, for all sufficiently large $n$,
\[
 \frac{R_n}{R_{n-1}}=\frac{u_{n+1}-\sqrt D}{u_{n+1}+\sqrt D}.
\]
The factors are eventually positive. The number of indices for any
fixed $u$ is at most $4\tau(|u^2-D|)$, with $\tau$ the divisor
function. As $\tau(m)\le2\sqrt m$, we have
$\sum_{j\ge N}|u_j|^{-3}<\infty$. The assertion follows on summing
$\log|(u-\sqrt D)/(u+\sqrt D)|=-2\sqrt D/u+O_D(|u|^{-3})$
and inverting the fractional linear map $q\mapsto(q-z_+)/(q-z_-)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:romeo-rate}]
Write $A=\max(1,\sup_j|a_j|)$, which is finite for each algorithm.
We show that
\begin{equation}\label{eq:romeo-cancel}
 \left|\sum_{j=N}^{n+1}\frac1{u_j}\right|\ll_{D,A}\log(n+2)
\end{equation}
after increasing $N$ so that $u_j^2>2D$ throughout the tail.
Let $\theta=1/(4(A+1))$. Mark the edge $(j,j+1)$ if
$|v_j|\le\theta\min(|u_j|,|u_{j+1}|)$. No two marked edges
share a vertex, since $|v_{j-1}v_j|=u_j^2-D>u_j^2/2$.
At a marked edge the recurrence gives
$|u_j+u_{j+1}|\le A|v_j|$ and
$|u_j|\le(1+A\theta)|u_{j+1}|$. Therefore
\[
 \left|\frac1{u_j}+\frac1{u_{j+1}}\right|
       \le A(1+A\theta)\frac{|v_j|}{u_j^2}.
\]
At a vertex $j$ belonging to no marked edge both $|v_{j-1}|$ and
$|v_j|$ exceed $\theta |u_j|/2$. Indeed a smaller $|v_j|$ would
give $|u_{j+1}|\ge(1-A\theta/2)|u_j|\ge|u_j|/2$ and mark the
right edge. The same argument with $u_{j-1}=a_{j-1}v_{j-1}-u_j$
marks the left edge if $|v_{j-1}|$ is too small.
The product formula then gives $|v_j|\asymp_A |u_j|$ at every
unmatched vertex.

Let $\rho(d)=\#\{r\bmod d:r^2\equiv D\pmod d\}$. We recall the
estimate $\sum_{d\le X}\rho(d)\ll_D X$ from the divisor
problem for quadratic polynomials \cite[Lemma~2]{HooleyQuad}. To see it
directly, let $\chi$ be the nonprincipal quadratic character of
$\mathbb Q(\sqrt D)$. For $\gcd(d,2D)=1$,
$\rho(d)\le(1*\chi)(d)$ by the prime-power formulas.
The nonnegative function $1*\chi$ has partial sums $O_D(X)$, since
$\sum_{b\le X}\chi(b)\lfloor X/b\rfloor
=X\sum_{b\le X}\chi(b)/b+O(X)$, and $\chi$ has bounded partial
sums. At each prime $l\mid 2D$ the numbers $\rho(l^k)$ are bounded
in $k$. For $k>v_l(D)$ the valuation of a root is forced to be
$v_l(D)/2$ whenever a root exists. After dividing out this fixed power, the
unit congruence has at most two roots for odd $l$, or four for $l=2$.
The sum of the reciprocals of integers supported on the finitely many
primes dividing $2D$ is finite. Multiplicativity now gives the estimate.

For $H\le |u_j|<2H$ count visits by the state $(u_j,v_j)$, whose
multiplicity is at most two. For fixed $d=|v_j|$ there are
$O(\rho(d)(H/d+1))$ such visits. At unmatched vertices $d\asymp_A H$,
so there are $O_{D,A}(H)$ of them and their absolute contribution to
\eqref{eq:romeo-cancel} is $O_{D,A}(1)$ per dyadic range.
At marked edges with $H\le|u_j|<2H$ the sum of the absolute values of
the paired contributions is at most a constant times
\[
 \frac1{H^2}\sum_{d\le 2\theta H}d\,\rho(d)(H/d+1)
     \ll_{D,A}1 .
\]
A finite interval cuts at most two marked edges, giving bounded
endpoint contributions. Sum over the $O(\log(n+2))$ dyadic ranges
with $H\le n+2$. In the remaining ranges each singleton or pair
contributes $O_A(1/(n+2))$, and there are at most $n+2$ terms.
This proves \eqref{eq:romeo-cancel}.

Proposition~\ref{prop:romeo-series} now gives
$|\log|R_n||\ll_x \log(n+2)$. Since
$q_n-z_+=(z_+-z_-)R_n/(1-R_n)$ and
$q_n-z_-=(z_+-z_-)/(1-R_n)$, this gives the claimed lower bounds
after increasing the constant. When $q_n\to z_+$, the quotient of
successive errors tends to one by the recurrence for $R_n$ and
$q_n-z_-\to z_+-z_-$. Interchanging the roots gives the other case.

For an eventually periodic word, let $H$ be the period matrix after
a prefix, doubling the period if necessary to make its determinant one.
Its two real fixed points are the two irrational conjugates of the
complete quotient, unless $H$ is scalar. The scalar case would make
all convergents along a residue class of the period equal to one
rational projective point, contrary to their $p$-adic convergence to the
irrational input. Thus $H$ has distinct real eigenlines and, since
$\det H=1$, distinct eigenvalue moduli. The powers of $H$ send every
rational line exponentially to the attracting eigenline, as the repelling
line is irrational. This applies to each of the finitely many positions
in a period. Reinserting a rational prefix preserves the rate at these
irrational real points.
\end{proof}

The same count gives a lower bound for the sum of the absolute values
of the digits. For every real quadratic orbit of any of the three
algorithms there is a constant $C_x$ such that
\[
             \sum_{j=1}^n|a_j|\ge\log(n+1)-C_x \qquad(n\ge1).
\]
On a periodic tail this sum grows linearly. Otherwise put
$s_n=\sum_{i=0}^{n-1}|a_i|$. In Euclidean operator norm,
$\|M(a)\|=\exp(\operatorname{arsinh}(|a|/2))\le e^{|a|/2}$.
The leading coefficient of the transported form $F_j$ in
Lemma~\ref{lem:romeo-forms} is, up to sign, the value of $F_0$
at the first column of $M(a_0)\cdots M(a_{j-1})$.
Hence $|v_j|\le H=C e^{s_n}$ for $j\le n$, with $C\ge1$
depending only on $F_0$. For a sufficiently large $j\le n$ put
$d=|v_j|$. Then $u_j^2\equiv D\pmod d$ and
$|u_j|\le\sqrt{D+Hd}$, since $D-u_j^2=v_jv_{j-1}$.
Each pair $(u_j,v_j)$ occurs at most twice. Counting the
$\rho(d)$ residue classes and summing over $d$ gives
\[
 n\ll_x 1+\sum_{d\le H}\rho(d)(1+\sqrt{H/d})\ll_x H .
\]
The last bound follows by partial summation from
$\sum_{d\le t}\rho(d)\ll_D t$. Taking logarithms proves the assertion.

\begin{corollary}\label{cor:romeo-sign}
If the digits of a real quadratic orbit of any of the three algorithms
eventually have one sign, its convergents have a projective real limit, with error $O(n^{-3})$ in projective distance.
In the nonperiodic case this limit differs from both real conjugates.
If all digits from $a_1$ on have one sign, the limit is finite.
\end{corollary}
\begin{proof}
Choose $N\ge1$ so that $a_{N+j}$ has a fixed sign $\sigma$ for $j\ge0$.
The positive continued fraction with digits $c_j=|a_{N+j}|$ has quadratic
$p$-adic value $\sigma x_N$. Its consecutive real convergents determine
nested intervals in $[c_0,c_0+1/c_1]$. Since $|x_{N+j}|_p=|c_j|_p\ge1$
and $|c_jc_{j+1}|_p>1$, the valuation computation in
Theorem~\ref{thm:ruban-rate} applies with $e_j=-v_p(c_j)\ge0$.
In its notation, \eqref{eq:ruban-growth} gives $T_{j+1}-T_j\gg1$,
since $f$ is bounded on the displayed interval. Thus the interval
lengths $1/T_{j+1}$ tend to zero. The rest of the proof of
Theorem~\ref{thm:ruban-rate} gives $1/T_{j+1}=O(j^{-3})$.

Restoring the sign gives a finite real limit $\eta$ for the original
tail, with $|\eta|\ge c_0>0$. The fixed prefix is Lipschitz in angular
distance on the real projective line. Its image of $\eta$ is finite
unless $B_{N-1}\eta+B_{N-2}=0$. For $N=1$ this denominator is $\eta$.

For a nonperiodic orbit $|u_n|\to\infty$ and the recurrence for
$v_{n+1}$ shows that $v_n$ eventually alternates in sign. As in
the proof of \cite[Proposition~26]{BMU} for Browkin~I,
$g_n=(-1)^nu_n$ has increments $(-1)^{n+1}a_nv_n$ of constant sign.
It is eventually monotone, of constant sign, and $|g_n|\to\infty$.
The alternating-series test gives convergence of
$\sum 1/u_n=\sum(-1)^n/g_n$. Proposition~\ref{prop:romeo-series}
now excludes both conjugates.
\end{proof}

\begin{corollary}\label{cor:romeo-large-digits}
Write $e_n=-v_p(a_n)$, and fix $\epsilon>0$. Along every nonperiodic
real quadratic orbit of the three algorithms,
\[
 |\log|R_n||\ll_{x,\epsilon}
  1+\sum_{j=N}^{n+1}p^{-(e_j+e_{j-1})/(1+\epsilon)}.
\]
If the series on the right converges, the convergents have a projective
real limit distinct from both conjugates. A sufficient digit condition
is $e_j+e_{j-1}\ge(1+\delta)\log_p j$ eventually for some $\delta>0$.
\end{corollary}
\begin{proof}
For the fixed $p$-adic root $s_0$ of $D$ and all integers $m$,
\[
 p^{v_p(m^2-D)}\ll_{D,p,\epsilon} (1+|m|)^{1+\epsilon}.
\]
Indeed the two-place Subspace Theorem \cite{SchlickeweiReal}, applied
to $(m,1)$ with forms $X,Y$ at infinity and $X-s_0Y,Y$ at $p$,
bounds $|m-s_0|_p$ below by a constant times
$(1+|m|)^{-1-\epsilon}$. Each exceptional rational line contains at
most one $(m,1)$, and $s_0$ is irrational. Applying the bound also to
$-s_0$ and using $\min\{v_p(m-s_0),v_p(m+s_0)\}\le v_p(2s_0)$
gives the displayed estimate.

In Lemma~\ref{lem:romeo-forms},
$v_p(v_j)=v_p(2s_0)+e_j$ eventually, since
$|x_j-x'_j|_p=p^{e_j}$. Substituting $m=u_j$ in the preceding estimate
and using $D-u_j^2=v_jv_{j-1}$ gives
$|u_j|^{-1}\ll_{x,\epsilon}p^{-(e_j+e_{j-1})/(1+\epsilon)}$
for large $j$. Proposition~\ref{prop:romeo-series} proves the claims,
taking $0<\epsilon<\delta$ in the last assertion.
\end{proof}

\section{Almost-sure real convergence}\label{sec:romeo-metric}

Romeo \cite[Conjecture~4]{RomeoReal} asks whether $|B_n|$ tends to
infinity with probability one for the three algorithms when $p\ge5$.
We use additive Haar measure on $\Qp$. The quadratic inputs considered
in \cite[Assumption~3]{RomeoReal} form a countable set of Haar measure zero.

\begin{theorem}\label{thm:romeo-haar}
For each odd prime $p$ and each of Browkin~I, Browkin~II and the
alternating algorithm of Murru and Romeo \cite[Algorithm~(5)]{MR24},
there is a constant $\lambda>0$ such that, for Haar-almost every
$x\in\Qp$, the convergents $q_n=A_n/B_n$ have a finite transcendental
real limit $L$ and
\[
 \lim_{n\to\infty}\frac{\log|B_n|}{n}=\lambda,\qquad
 \lim_{n\to\infty}\frac{\log|q_n-L|}{n}=-2\lambda.
\]
The irrationality exponent of $L$ is finite.
\end{theorem}

For $k\ge0$, let $S_k$ be the set of $m/p^k$ with $m\in\Z$,
$p\nmid m$ and $|m|<p^{k+1}/2$. For $k\ge1$, let $T_k$ be the
corresponding set with $|m|<p^k/2$. Write
$S=\bigcup_{k\ge1}S_k$ and $T=\bigcup_{k\ge1}T_k$.
In particular, $S_0=\Sigma_p\setminus\{0\}$.

\begin{lemma}\label{lem:romeo-words}
Under normalized Haar measure on any coset $a_0+p\Zp$ with
$s(a_0)=a_0$, the pairs $(a_{2j+1},a_{2j+2})$, $j\ge0$, are
independent and identically distributed. Each allowed pair $(u,v)$
has probability $|u|_p^{-2}|v|_p^{-2}$. The sets of allowed pairs are
\[
\begin{array}{ll}
\text{Browkin I} & S\times S,\\[2pt]
\text{Browkin II} & (T\times S_0)\ \cup\
  \{(b-\sgn b,\sgn b):b\in T\},\\[2pt]
\text{Murru--Romeo} & T\times(S_0\cup S).
\end{array}
\]
\end{lemma}
\begin{proof}
Put $y_j=\alpha_{2j}-a_{2j}\in p\Zp$. The inverse branch for the
next pair $(u,v)$ sends $z=y_{j+1}$ to
\[
 y_j=\frac{1}{u+1/(v+z)},\qquad z\in p\Zp.
\]
Here $\alpha_{2j+2}=v+z$, so $s(\alpha_{2j+2})=v$. In Browkin~I,
$|v|_p>1$ gives $1/(v+z)\in p\Zp$, and the preceding digit is $u$.
The Browkin~I branches $y\mapsto1/y-u$ are fractional linear maps of
the type considered by Rao and Yasutomi \cite{RaoYasutomi}. The
cylinder argument of Choudhuri and Makadiya \cite{ChoudhuriMakadiya}
for Ruban's representatives (Lemmas~13 and~15 of the preprint) also
applies to balanced representatives.
For Murru--Romeo, $|v|_p\ge1$ gives $1/(v+z)\in\Zp$, so the preceding
odd truncation is $u\in T$.

In Browkin~II the next even quotient is a unit. If the odd truncation
$b\in T$ is uncorrected, its remainder $1/(v+z)$ is a unit and every
$v\in S_0$ is possible. If it is corrected, the odd digit is
$u=b-\sgn b$, and its remainder is congruent to $\sgn b$ modulo $p$.
Thus $v=\sgn b$. Conversely, with this value of $v$ we have
$u+1/(v+z)\in b+p\Zp$, which activates the correction. These
conditions exhaust the possibilities. Indeed, an odd complete quotient has
norm greater than one. Its remainder belongs to $p\Zp$ in Browkin~I,
to $\Zp^\times$ in Browkin~II and to $\Zp$ in Murru--Romeo.

On each branch $|v+z|_p=|v|_p\ge1$ and
$|u+1/(v+z)|_p=|u|_p>1$. Inversion sends a ball $c+r\Zp$ with
$|r|_p<|c|_p$ onto $c^{-1}+(r/c^2)\Zp$ and scales distances by
$|c|_p^{-2}$. Each branch therefore maps $p\Zp$ onto a ball with
relative Haar measure $|u|_p^{-2}|v|_p^{-2}$. Conditional on this
branch, the new remainder $y_{j+1}$ is again uniform on $p\Zp$. The branch balls are
disjoint and cover $p\Zp$ up to the countable set of terminating
inputs. Since $y_0$ is uniform on $p\Zp$, iteration gives the asserted
pair law.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:romeo-haar}]
Fix the initial coset. Write $G_j=M(a_{2j-1})M(a_{2j})$ for $j\ge1$.
These matrices are independent and identically distributed in
$\mathrm{SL}_2(\mathbb R)$. All digit matrices and their inverses have
uniformly bounded real norm, since the digits lie in a bounded real
interval. In particular, the law $\mu$ of $G_j$ has a finite exponential
moment. Put $h=1/p$ and take $e=h$ for Browkin~I and $e=1$ for the other
two algorithms. By Lemma~\ref{lem:romeo-words}, the support contains
$Q_+=M(h)M(e)$ and $Q_-=M(-h)M(e)$. The trace of $Q_+$ is $2+he>2$.
A finite invariant set on $\mathbb P^1(\mathbb R)$ would be invariant
under the group generated by the support. The translation
\[
 Q_+Q_-^{-1}=\begin{pmatrix}1&2h\\0&1\end{pmatrix}
\]
would force it to lie in $\{\infty\}$, whereas $Q_+\infty=h+1/e$ is
finite. The semigroup is therefore strongly irreducible and contains a
proximal element. Its top Lyapunov exponent $\gamma$ is positive by
Furstenberg's theorem \cite[Theorem~8.6]{FurstenbergReal}.

Put $H_m=G_1\cdots G_m$ and equip the projective line with the distance
\[
 d([v],[w])=\frac{|\det(v,w)|}{\|v\|\,\|w\|}.
\] For every $\epsilon>0$
there are $c,C>0$ such that, uniformly in nonzero rows $f$ and columns $v$,
\[
 \mathbb P\left(\left|\log\frac{|fH_mv|}{\|f\|\,\|v\|}-m\gamma\right|
                    >m\epsilon\right)\le C e^{-cm},
 \qquad \log 0=-\infty.
\]
Indeed, the logarithm of the coefficient ratio equals
$\log(\|H_mv\|/\|v\|)+\log d(H_m[v],\ker f)$. The two bounds of
\cite[Proposition~2.1]{DKWReal} apply with $\epsilon/2$. Reversing the
order of an iid sample preserves its law.

Put $w=(1,0)^{\mathsf T}$. Apply the estimate with $v=w$ and with
$v=M(a_{2m+1})w$. The latter vector is independent of $H_m$ and has norm
between $1$ and a fixed constant. Applying Borel--Cantelli with
$\epsilon=1/k$, $k\ge1$, shows that for each fixed $f\ne0$, almost surely
\[
 \lim_{n\to\infty}\frac1n\log|fM(a_1)\cdots M(a_n)w|
   =\lambda,\qquad \lambda=\frac{\gamma}{2}.
\]
Taking $f=(0,1)M(a_0)=(1,0)$ gives the assertion for $B_n$. Almost
surely all sufficiently late denominators are nonzero, and
\[
 |q_n-q_{n-1}|=|B_nB_{n-1}|^{-1}=\exp(-2\lambda n+o(n)).
\]
Summation gives a finite limit $L$ and
$\limsup_{n\to\infty}n^{-1}\log|q_n-L|\le-2\lambda$.

With $f=(0,1)$ the same argument gives, simultaneously for all $j\ge0$,
a real limit $Z_{2j+1}$ of the tail beginning at $a_{2j+1}$. These
limits have a common law $\nu$. The identity $Z_1=G_1Z_3$ and the
independence of $Z_3$ from $G_1$ make $\nu$ the stationary measure of
$\mu$. By \cite[Proposition~2.2]{DKWReal}, there are $C,\delta>0$ such
that $\nu\{z:d(z,t)<r\}\le Cr^\delta$ for every projective point $t$
and $0<r<1$. Thus $\nu$ gives mass zero to each point. Since the real algebraic
numbers are countable, the $Z_{2j+1}$ are all almost surely
transcendental. The identities $Z_{2j}=a_{2j}+1/Z_{2j+1}$ for $j\ge1$
and $L=a_0+1/Z_1$ give the same conclusion for the even tails and for $L$.

On the fixed initial coset, the law of $L$ is the image of $\nu$ under
the projective transformation $z\mapsto a_0+1/z$. Its inverse is
Lipschitz for $d$, so an interval of real length $r\le1$ has probability
$O_{a_0}(r^\delta)$. Fix an integer $K\ge1$ and $\tau>2/\delta$.
For each $b\ge1$ there are $O_K(b)$ integers $a$ with $|a/b|\le K+1$.
Since $\sum_{b\ge1} b^{1-\tau\delta}<\infty$, Borel--Cantelli gives
probability zero to the event that $|L|\le K$ and $|L-a/b|<b^{-\tau}$
for infinitely many rationals $a/b$ in lowest terms. Taking all $K$
proves the assertion about the irrationality exponent.

Taking $t=0,\infty$ gives
$\nu\{|z|>R\}+\nu\{|z|<R^{-1}\}\ll R^{-\delta}$ for $R\ge2$.
With $R=\exp(\epsilon j)$, Borel--Cantelli gives
$\big|\log|Z_{2j+1}|\big|=o(j)$ almost surely. Since all digits are
bounded, the even-tail identity gives $\log^+|Z_{j}|=o(j)$ over both
parities. The complete-tail formula now yields
\[
 |q_n-L|=\frac{1}{|B_n|\,|B_n Z_{n+1}+B_{n-1}|}
        \ge \exp(-2\lambda n-o(n)).
\]
This proves the error exponent. The pair law is the same on every
initial coset. These cosets form a countable partition of $\Qp$, giving
the conclusion for additive Haar measure.
\end{proof}

\begin{proposition}\label{prop:romeo-moments}
For any Browkin~I digit $a=a_n$ with $n\ge1$, under the Haar law of
Lemma~\ref{lem:romeo-words},
\[
 \mathbb P(v_p(a)=-k)=(p-1)p^{-k},\qquad
 \mathbb E(|a|\mid v_p(a)=-k)=\frac p4+\frac1{4p^{2k}}
 \quad(k\ge1).
\]
Consequently
$\mathbb E|a|=p/4+1/(4(p^2+p+1))$ and
$\mathbb E v_p(a)=-p/(p-1)$.
\end{proposition}
\begin{proof}
The set $S_k$ has $(p-1)p^k$ elements. Since
$\sum_{k\ge1}|S_k|p^{-2k}=1$, the product formula in
Lemma~\ref{lem:romeo-words} gives each digit in $S_k$ probability
$p^{-2k}$. Given $v_p(a)=-k$, put $H=(p^{k+1}-1)/2$ and
$J=(p^k-1)/2$. Summing $|m|$ for $|m|\le H$ and removing multiples
of $p$ gives
\[
 \mathbb E(|a|\mid v_p(a)=-k)
 =\frac{H(H+1)-pJ(J+1)}{(p-1)p^{2k}}
 =\frac p4+\frac1{4p^{2k}}.
\]
Geometric summation gives the remaining formulas. The calculation in
\cite[Theorem~26]{RomeoReal} includes numerators divisible by $p$ in
the conditional mean. The positive quantity in
\cite[Proposition~24]{RomeoReal} is the mean of $-v_p(a)$.
\end{proof}

\begin{remark}\label{rem:romeo-bounded}
There are quadratic inputs with bounded real denominators for every odd
prime. For Browkin~I, take $a=c/p$, $1\le c\le(p-1)/2$. By Hensel's
lemma $Y^2-cY+p^2$ has a root $Y\equiv c\pmod{p^2}$. Then $x=Y/p$
satisfies $x^2-ax+1=0$ and $s(x)=a$. As $1/(x-a)=-x$, the period is
$(a,-a)$. For Browkin~II and Murru--Romeo, let $y$ be the root of
$Y^2-Y+p$ congruent to $1$ modulo $p$. The even digit is $1$ and
$1/(y-1)=-y/p$. Since $(-y/p)-(-1/p)=(1-y)/p=1/y$ is a unit,
$t(-y/p)=-1/p$ and the next even quotient is again $y$. The period
matrices have determinant one and traces $2-a^2$ and $2-1/p$,
respectively. Both traces have absolute value less than two, so the
matrix powers and all continuant denominators are bounded. Both
quadratic fields are imaginary.
\end{remark}

The continuant $B_n$ is a rational number. Let $D_n$ denote the
positive denominator of the convergent $q_n$ in lowest terms.

\begin{corollary}\label{cor:ordinary-denominator-rates}
For Browkin~I, Browkin~II and the alternating algorithm of Murru and
Romeo, respectively, let $\kappa$ have the values
\[
 \frac{p}{p-1},\qquad \frac{p}{2(p-1)},\qquad \frac{p+1}{2(p-1)}.
\]
In the notation of Theorem~\ref{thm:romeo-haar}, for Haar-almost every
$x\in\Qp$ we have $n^{-1}\log D_n\to\lambda+\kappa\log p$ and
\[
 \lim_{n\to\infty}\frac{-\log|L-q_n|}{\log D_n}
   =\frac{2\lambda}{\lambda+\kappa\log p}<1,\qquad
 \lim_{n\to\infty}\frac{-\log|x-q_n|_p}{\log D_n}
   =\frac{2\kappa\log p}{\lambda+\kappa\log p}>1.
\]
In particular, $D_n|L-q_n|\to\infty$ almost surely.
\end{corollary}
\begin{proof}
Write $k_j=-v_p(a_j)$ for $j\ge1$. Every odd digit has
$\mathbb P(k_j=k)=(p-1)p^{-k}$ for $k\ge1$, by
Lemma~\ref{lem:romeo-words}. At even indices Browkin~I has the same
law, Browkin~II has $k_j=0$, and Murru--Romeo has
$\mathbb P(k_j=k)=(p-1)p^{-k-1}$ for $k\ge0$. Thus $\kappa$ is half
the mean of $k_1+k_2$. The value $p/(p-1)$ also occurs for Ruban's
representatives over $\Qp$ in Choudhuri and Makadiya
\cite{ChoudhuriMakadiya}, Proposition~23 of the preprint.
The strong law for the independent digit pairs
and Borel--Cantelli for their geometric tails give
$n^{-1}\sum_{j=1}^n k_j\to\kappa$ and $k_{n+1}/n\to0$ almost surely.

The continuant recurrence gives $|B_n|_p=p^{\sum_{j=1}^n k_j}$,
since $|a_ja_{j+1}|_p>1$. The determinant identity implies that
$A_n$ and $B_n$ have no common prime factor different from $p$
in $\Z[1/p]$. Hence
\[
 D_n=|B_n|\,|B_n|_p\max(1,|q_n|_p).
\]
The last factor is bounded since $q_n\to x$ in $\Qp$. Moreover
$|x-q_n|_p=(|B_n|_p^2|\alpha_{n+1}|_p)^{-1}$ and
$|\alpha_{n+1}|_p=p^{k_{n+1}}$. These identities and
Theorem~\ref{thm:romeo-haar} give the three limits.

It remains to show $\lambda<\kappa\log p$. For Browkin~I the
absolute values of the entries of each $M(a_j)$ are bounded by the corresponding
entries of $M(p/2)$, whose spectral radius is less than $p$.
For the other two algorithms the absolute values of the entries of each digit-pair
matrix are bounded by those of $M(U)M(V)$, with $(U,V)=(1,(p-1)/2)$
for Browkin~II and $(U,V)=(1/2,p/2)$ for Murru--Romeo.
Both comparison matrices have determinant one and trace
$2+UV<p+p^{-1}$, so their spectral radii are less than $p$.
The same entrywise bounds hold for products. It follows that
$\lambda<\log p$ for Browkin~I and $2\lambda<\log p$ for
the other two algorithms, as required.
\end{proof}

\section{The cubic case of the multidimensional periodicity problem}
\label{sec:sty-cubic}
We use the inversion and row reduction of Saito, Tamura and Yasutomi
and evaluate the rational translation on the resulting coordinates.
Formula~(4) of arXiv:1705.06122v3, the version of \cite{STY} used
for the numbered results below, evaluates the translation on the input.
An earlier affine map $\Phi_{3A}^{[\varepsilon,z]}$ in
\href{https://arxiv.org/abs/1705.06122v1}{arXiv:1705.06122v1}, Sect.~5,
also reduces the constants after the row operations. It uses the first
coordinate as pivot and orders the nonconstant columns by increasing
powers of $z$.
Throughout this section $p$ is any prime. Write $v=v_p$, put
$v(0)=+\infty$, and let $R=\mathbb Q\cap\mathbb Z_p$.
For $x\in\mathbb Q_p$, take its digits in $\{0,\ldots,p-1\}$.
Write $[x]_p$ for its terms of degree at most zero and
$\langle x\rangle_p=x-[x]_p$.
The possible values of $[x]_p$ form
$\mathcal D=\mathbb Z[1/p]\cap[0,p)$, a set of representatives modulo
$p\mathbb Z_p$.

Let $K=\mathbb Q(z)\subset\mathbb Q_p$ have degree three, where
$z\in p\mathbb Z_p$ satisfies Condition H of Saito, Tamura and Yasutomi.
Thus its monic minimal polynomial is
\[
 f(X)=X^3+aX^2+bX+cp^k,\qquad
 a\in R,\quad b,c\in R^\times,\quad k=v(z)>0 .
\]
Every cubic field contained in $\mathbb Q_p$ has such a generator by
\cite[Proposition~2.3]{STY}.
For a $\mathbb Q$-basis $1,x,y$ of $K$, set $m_y=v(y)$ and $j=\max(m_y-v(x),0)$.
First take $p^jx/y$ and $p^{m_y}/y$ and subtract from each its digit of
degree zero. Both resulting elements belong to $p\mathbb Z_p$.
Write them in the basis $z^2,z,1$ and reduce their first two columns
by row operations in $\mathrm{GL}_2(R)$ as in \cite[Sect.~4.4]{STY}.
Apply the same operations to the constant column.
Finally subtract $\langle c_0\rangle_p$ from each coordinate with
rational constant $c_0$. Denote this map by $T$. If $G_2(\alpha)$
is the vector after inversion and subtraction of the digits of degree zero,
then our translation is $\gamma'(G_2(\alpha))$ in the notation of
\cite[Sect.~4.4]{STY}. We take the sign in the inversion to be $+1$.
An initial basis may be any basis in $K$. After one step the two coordinates
belong to $p\mathbb Z_p$. We use periodicity in the sense of
\cite[Sect.~3]{STY}, namely equality of two remainders at distinct indices.

\begin{theorem}\label{thm:sty-cubic}
For every prime $p$, every cubic generator $z$ satisfying Condition H
and every basis $1,x,y$ of $\mathbb Q(z)$, the sequence
$T^n(x,y)$ is eventually periodic.
\end{theorem}

\begin{proof}
We show that only finitely many reduced coefficient matrices occur along
each orbit. After one step the pair has the form
\[
 x=p^d z^2+u z+C,\qquad y=p^e z+D,
\]
where $d,e\in\mathbb Z$, $u$ contains only digits of degree less than $e$,
and $C,D\in\mathcal D$. Indeed, multiplication by the pivot $y$
sends $1,x/y,1/y$ to the basis $y,x,1$. Scaling the inverted coordinates
by nonzero rationals, adding rational constants and performing invertible
row operations preserve independence with $1$. Thus both diagonal pivots
are nonzero. Since $x,y\in p\mathbb Z_p$, the constants are
$C=[-p^d z^2-uz]_p$ and $D=[-p^e z]_p$.

Write $y=p^e(z+t)$. If $e+k>0$, then $D=t=0$.
Otherwise $v(D)=e+k$ and $v(t)=k$. In both cases
$v(z+t)=v(y)-e$. Since $f(z)=0$, we have
\[
 \frac{1}{z+t}=
 -\frac{z^2+(a-t)z+b-at+t^2}{f(-t)} .
\]
The numerator evaluated at $z$ is a $p$-adic unit, whence
$v(f(-t))=v(z+t)$.

Put $P(X)=p^dX^2+uX+C$, $r=P(-t)$ and $j=\max(v(y)-v(x),0)$.
The rows of nonconstant coefficients after inversion generate over $R$
a lattice with basis
\begin{equation}\label{eq:sty-lattice}
 V=(1,a-t),\qquad \rho V+p^h(0,1),\qquad
 h=d+j-e,\quad v(\rho)=v(r)+j-v(y).
\end{equation}
Indeed the row from $p^{v(y)}/y$ is
$-p^{v(y)-e}V/f(-t)$, a unit multiple of $V$. Division of $P(X)$ by
$X+t$ gives the other row with $\rho=-p^{j-e}r/f(-t)$.
Write $d',e',u'$ for the next reduced entries.
The first column and the determinant give
\[
 d'=\min(0,v(\rho)),\qquad e'=h-d'.
\]
If $d'=0$, subtract the term $\rho V$ in \eqref{eq:sty-lattice}.
It follows that $u'$ is the representative of $a-t$ modulo $p^{e'}R$
with digits of degree less than $e'$. In particular $u'\in R$.
After two steps every lattice under consideration has a primitive vector
$(1,A)$ with $A\in R$, by \eqref{eq:sty-lattice}.
Here primitive means that it is a member of an $R$-basis of the lattice.
In particular $d\le0$ from the second step onward.

For a reduced matrix with rows $(p^d,u),(0,p^e)$, put
\[
 m=\min(d,e,v(u)),\qquad B=d+e-2m .
\]
The minimum valuation amongst all entries and the determinant valuation
are unchanged by invertible row operations over $R$. Hence $m$ and $B$
can be read from any basis of the lattice.
Suppose first that $e\ge0$, so $t=0$ and $v(y)=e+k$.
We have $v(C)\ge m+k$ and $v(x)\ge m+k$.
Indeed $p^d z^2+uz$ has valuation at least $m+k$.
If its valuation is positive then $C=0$.
Otherwise its valuation equals $v(C)$ and $v(x)\ge1$.
Consequently $j\le e-m$, and both $v(\rho)$ and $h$ are
at least $m+j-e$. Equation~\eqref{eq:sty-lattice} now gives
$m'\ge m+j-e$ and
\[
 B'=h-2m'\le B-j .
\]

Suppose next that $e<0$ and $d<0$, at a step where the primitive
vector $(1,A)$ is available. Its basis coefficients in the reduced rows
are $p^{-d}$ and $(A-p^{-d}u)/p^e$. The first is in $pR$, so the
second is a unit. Since $A\in R$ and $e<0$, this implies $v(u)=d+e$.
Now
\[
 x-r=(z+t)\{p^d(z-t)+u\},\qquad v(x-r)=v(y)+d .
\]
To see the last equality, use $v(z-t)\ge k$ and
$v(u)=d+e<d+k$. Put $l=\min(v(x),v(y))$. Since $v(x)\ge l$, the valuations
of $r$ and $x-r$ coincide whenever either is less than $l$. Hence
\[
 d'=\min(0,v(r)-l)=\min(0,v(y)+d-l)=\min(0,d+j).
\]
If $d'<0$, then $e'=-e>0$. By the primitive vector at the next step,
$p^{-d'}u'\in R$, since its difference from an element of $R$ belongs
to $p^{e'}R$. Thus $m'=d'$ and again $B'=B-j$.

It follows that an orbit with $d<0$ at every step from the second onward
has bounded $B$. Here $m\le d<0$. If $e\ge0$, then
$B=(d-m)+(e-m)\ge-m$. If $e<0$, we found that $v(u)=d+e$, so
$m=d+e$ and $B=-m$. Thus both $d$ and $e$ lie between $m\ge-B$
and $m+B\le B$.
All nonzero digits of $u$ have degrees between $m$ and $e-1$. This gives
finitely many possible reduced matrices, and the rational constants
are uniquely determined. The orbit is eventually periodic.

It remains to consider an orbit reaching $d=0$ from the second step
onward. We have shown that $u\in R$, so $C=0$.
For $e\ge0$ one has $t=0$ and $r=0$. For $e<0$ the digit condition
gives $u=0$, so $x=z^2$ and $r=t^2$. Since $v(t)\ge k$, we have
$v(r)\ge2k=v(x)$, including $t=0$. In either case
\eqref{eq:sty-lattice} gives $d'=0$, so $d$ stays zero.

For $e\ge0$ the recurrence is
\[
 e'=-\min(e,v(z+u))\le0.
\]
For $e=-s<0$ it gives $e'=s+\max(v(y)-2k,0)>0$ and
$u'\equiv a-t\pmod {p^{e'}R}$. At the following step,
\[
 |e''|=\min(e',v(z+a-t)).
\]
Set $L=v(2z+a)$, a finite nonnegative integer.
If $s\ge L$, then $v(z+t)=s+v(y)>L$, so $v(z+a-t)=L$.
There are only finitely many positive $s<L$, and each determines $t$
uniquely from the second coordinate. Hence the magnitudes of all negative
exponents in this part of the orbit are bounded. Each negative exponent
also determines the following positive one. If $e=0$, then $u=0$ and the
pair $(z^2,z)$ is fixed. Thus only finitely many exponents occur.
The coefficient $u$ is integral with digits of degree less than $e$,
so it too takes only finitely many values. This proves the result.
\end{proof}

\subsection{The two translations in arbitrary degree}
Now let $K=\mathbb Q(z)\subset\mathbb Q_p$ have degree $s+1\ge2$,
and assume that $z$ satisfies Condition H. Define $T$ as above, using
the last coordinate as pivot and the column order $z^s,z^{s-1},\ldots,z,1$.
Write the equation of $z$ as
\[
 z^{s+1}+a_1z^s+\cdots+a_s z+cp^k=0,\qquad
 a_1,\ldots,a_s,c\in R,\quad a_s,c\in R^\times,\quad v(z)=k>0 .
\]
Write $G_{s,\varepsilon}(\alpha)$ for the last-coordinate inversion with
sign $\varepsilon\in\{-1,1\}$ followed by subtraction of the digits of
degree zero, and put $G_s=G_{s,1}$. In formula~(4) of
\cite[Sect.~4.4]{STY} the row operation is computed from
$G_s(\alpha)$ for either sign and the translation is evaluated on $\alpha$.
If $A_\alpha$ is the matrix of the nonconstant
coefficients in the ordered basis $z^s,\ldots,z,1$ and $C_\alpha$ is
the column of constants, write $U_\alpha\in\mathrm{GL}_s(R)$ for the
row operation reducing $A_\alpha$. Then
$\gamma'(\alpha)=-\langle U_\alpha C_\alpha\rangle_p$, with
the brackets taken coordinatewise. The resulting map is
\[
 T_{0,\varepsilon}(\alpha)
 =U_{G_s(\alpha)}G_{s,\varepsilon}(\alpha)+\gamma'(\alpha).
\]

\begin{proposition}\label{prop:sty-literal}
Let $\ell>p$ be a prime at which the coefficients of the monic minimal
polynomial of $z$ are integral, and put $S=\mathbb Q\cap\mathbb Z_\ell$.
Write $\alpha=A(z^s,\ldots,z)^t+C$, where $A\in\mathrm{GL}_s(S)$
has last row $(0,\ldots,0,q)$ and $C=(C_1,\ldots,C_s)^t\in\mathbb Q^s$.
Suppose $|C_i|_\ell\le M=|C_s|_\ell>1$ for all $i$, with
$|\ell|_\ell=1/\ell$. After $n$ steps of $T_{0,\varepsilon}$, the
rational constant in the last coordinate has $\ell$-adic absolute value
$M^{2^n}$, even if the signs vary from step to step. In particular the
expansion for either fixed sign is not eventually periodic.
\end{proposition}

\begin{proof}
Every invertible $p$-reduced matrix has diagonal entries which are powers
of $p$ and entries above the diagonal in $\mathbb Z[1/p]$. It therefore
belongs to $\mathrm{GL}_s(S)$. The nonconstant matrix of
$G_{s,\varepsilon}(\alpha)$ is $\varepsilon$ times that of $G_s(\alpha)$.
Thus after one step the nonconstant matrix is $\varepsilon H$ with $H$
$p$-reduced. The translation changes only the constants. The current
nonconstant matrix $A$ therefore lies in $\mathrm{GL}_s(S)$ at every
step, including the first by hypothesis. Its row operation
$U_\alpha=(U_\alpha A)A^{-1}$ also lies in $\mathrm{GL}_s(S)$.

At the current step write $y=\alpha_s=qz+D$, where $D=C_s$ and
$q$ is an $\ell$-adic unit. This holds initially because $A$ has the
stated last row and unit determinant over $S$. At each later step
$q=\pm p^e$ for some integer $e$. Assume that $|C_i|_\ell\le M=|D|_\ell>1$ for all $i$.
The inverted coordinates before row reduction are
$g_i=a_i\alpha_i/y-\delta_i$ for $i<s$ and
$g_s=b/y-\delta_s$, where $b=\varepsilon p^{v_p(y)}$ and
$a_i=\varepsilon p^{\max(v_p(y)-v_p(\alpha_i),0)}$.
The $\delta_i$ lie between $0$ and $p-1$, and $\delta_s\ne0$ because
$b/y$ is a $p$-adic unit. Define a $\mathbb Q$-linear functional $\mu$
on the current basis by
\[
 \mu(1)=\delta_s/b,\qquad
 \mu(y)=1,\qquad \mu(\alpha_i)=\delta_i/a_i\quad(i<s).
\]
Since $\ell>p$, the first value is an $\ell$-adic unit and the others
are integral at $\ell$. The functional $\lambda(w)=\mu(yw)$ satisfies
$\lambda(1)=1$ and $\lambda(g_i)=0$ for every $i$.

From $\alpha=A(z^s,\ldots,z)^t+(C_1,\ldots,C_s)^t$ and the
integrality of $A^{-1}$ we obtain $|\mu(z^j)|_\ell\le M$
for $1\le j\le s$. The minimal polynomial gives this bound also for
$j=s+1$. Moreover $q\mu(z)=1-D\mu(1)$ gives $|\mu(z)|_\ell=M$.
Consequently
\[
 |\lambda(z^j)|_\ell
 =|q\mu(z^{j+1})+D\mu(z^j)|_\ell\le M^2
 \quad(1\le j\le s),\qquad |\lambda(z)|_\ell=M^2 .
\]
After the row operations all inverted coordinates are still annihilated
by $\lambda$. Thus their new constants are the entries of
$-A'(\lambda(z^s),\ldots,\lambda(z))^t$, where $A'=\varepsilon H$
is the new nonconstant matrix. They have absolute value at most $M^2$,
and the last has absolute value exactly $M^2$ because the only nonzero
entry in the last row of $A'$ is an $\ell$-adic unit.
All entries of $U_\alpha C$ have absolute value at most $M$.
Since the truncation $[c_0]_p$ of a rational number belongs to
$\mathbb Z[1/p]$, the entries of the input translation
$-\langle U_\alpha C\rangle_p$ also have absolute value at most $M$.
Thus the new constants satisfy the same inequalities with $M^2$ in
place of $M$, independently of the sign at this step. Induction proves
the formula and shows that no two remainders are equal. For either fixed
sign, the branch data also fail to be eventually periodic. Indeed, from
the first iterate onward the current nonconstant matrix is a $p$-reduced
matrix multiplied by $\varepsilon$, so $U_\alpha=\varepsilon I$.
The last entry of $\gamma'(\alpha)$ then has absolute value $|D|_\ell$.
\end{proof}

\begin{corollary}\label{cor:sty-dense-higher}
For each prime $\ell$ as in Proposition~\ref{prop:sty-literal}, there is
a dense set of $\alpha\in\mathbb Q_p^s$ with $1,\alpha_1,\ldots,\alpha_s$
a $\mathbb Q$-basis of $K$ for which $T(\alpha)=(z^s,\ldots,z)$ is fixed by
$T$. For the same $\alpha$ and either sign $\varepsilon$, the rational
constant in the last coordinate of $T_{0,\varepsilon}^n(\alpha)$ has
$\ell$-adic absolute value $\ell^{2^n}$ for every $n\ge0$.
\end{corollary}
\begin{proof}
If the nonconstant coefficient matrix of $G_s(\alpha)$ belongs to
$\mathrm{GL}_s(R)$, its $p$-reduced form is the identity.
Each output coordinate of $T$ lies in $p\mathbb Z_p$ and its nonconstant
part is a positive power of $z$. Its normalized constant must therefore
be zero. This gives $T(\alpha)=(z^s,\ldots,z)$. For the power basis
the nonpivot ratios are $z^{s-1},\ldots,z$, and
\[
 p^k/z=-(z^s+a_1z^{s-1}+\cdots+a_s)/c
\]
has integral coefficients at $p$ with leading coefficient a unit.
The matrix is thus unimodular and the power basis is fixed. This
unimodular-matrix argument for a family with last coordinate $z$ appears
in the proof of \cite[Theorem~6.2]{STY}.

Take a target $(x_1,\ldots,x_s)$ with all coordinates nonzero. Choose
$q\in1+\ell\mathbb Z[1/p]$ so that $qz$ is arbitrarily close to $x_s$
and has the same valuation. For $i<s$, put
$j_i=\max(v(x_s)-v(x_i),0)$. Choose $r_i\in\mathbb Z[1/p]$ so that
\[
 \beta_i=q p^{-j_i} z(z^{s-i}+r_i)
\]
is arbitrarily close to $x_i$ with the same valuation, and set
$\beta_s=qz$. These choices are possible by density of
$\mathbb Z[1/p]$ in $\mathbb Q_p$. The nonconstant matrix of $\beta$
is upper triangular with entries in $S$ and diagonal entries
$q p^{-j_1},\ldots,q p^{-j_{s-1}},q$, all units at $\ell$.
In particular $1,\beta_1,\ldots,\beta_s$ is a basis. The scaled
nonpivot ratios are $z^{s-i}+r_i$, and the scaled pivot reciprocal is
$(p^{v(q)}/q)(p^k/z)$. Thus the nonconstant coefficient matrix of
$G_s(\beta)$ belongs to $\mathrm{GL}_s(R)$.

Replace the last coordinate $qz$ by $qz+t$, leaving the others fixed.
For rational $t$ sufficiently close to zero in $\mathbb Q_p$, the
valuations determining the inversion exponents do not change. The
coefficients of $(qz+t)^{-1}$ in the power basis are rational functions
of $t$ regular at zero. Indeed the determinant of multiplication by
$qz+t$ is nonzero at $t=0$. Consequently the nonconstant coefficient
matrix after inversion varies continuously at zero. Since
$\mathrm{GL}_s(\mathbb Z_p)$ is open in the space of $p$-adic matrices,
a sufficiently small rational $t$ keeps this matrix in $\mathrm{GL}_s(R)$.

Now take $t=p^N/\ell$ for a sufficiently large integer $N$. For the
resulting vector $\alpha$ we have $T(\alpha)=(z^s,\ldots,z)$. Its
input coefficient matrix is the same as that of $\beta$, its last
coordinate is $qz+t$, and its rational constants are zero except for
$t$, with $|t|_\ell=\ell$. Proposition~\ref{prop:sty-literal} gives
the claimed growth. Taking the initial approximations sufficiently close and then $N$
sufficiently large places $\alpha$ in any prescribed neighborhood of the
target. Such targets are dense in $\mathbb Q_p^s$.
\end{proof}

Taking $A=I$ and $C=(0,\ldots,0,p/\ell)^t$ in
Proposition~\ref{prop:sty-literal} gives an explicit basis whose expansion is not eventually periodic
for every $z$ satisfying Condition H. Thus formula~(4) of arXiv:1705.06122v3
gives counterexamples to \cite[Conjecture~1]{STY} for both signs.
In degree two they also contradict \cite[Theorem~5.5]{STY} for that
formula. For example, let $p=3$, $\ell=5$ and let $z\in3\mathbb Z_3$
be the root of $X^2+X+3$. This polynomial is irreducible over $\mathbb Q$
and has a simple root at zero modulo $3$. Starting from $z+3/5$, the
first three rational constants for the positive sign, including the
initial one, are $3/5$, $18/25$ and $891/625$. For the negative sign
they are $3/5$, $21/25$ and $-1572/625$.

For the cubic example take the root $z\in3\mathbb Z_3$ of $X^3+X+3$.
The polynomial has no rational root and its derivative at zero is a
$3$-adic unit. For $(z^2,z+3/5)$ the powers of $5$ in the denominators
are unbounded under $T_{0,\varepsilon}$ for either sign. The orbit
under $T$ is eventually periodic by Theorem~\ref{thm:sty-cubic}.

The 2018 exposition \cite[pp.~69--70, Theorem~7 and Proposition~8]{STY2018}
uses the same descending order of powers and writes $\gamma'(\alpha)$.
It announces cubic periodicity for generators satisfying $a\in pR$ or
$a+c\in pR$, and the existence of such a generator in each embedded cubic
field. Both statements are attributed there to a manuscript by Yasutomi
then in preparation. The cubic example above has $a=0$, so the announced
periodicity fails for the displayed input translation at either sign.
Yasutomi also announced periodicity for every basis in every embedded
cubic field in a conference abstract \cite{YasuCubicTalk}. That abstract
does not specify the transformation. Theorem~\ref{thm:sty-cubic} uses
the output translation and covers every generator satisfying Condition H.

\subsection{A single pivot rule on a dense set of cubic bases}
In \cite[Conjecture~2]{STY} the row matrix is the identity and the
pivot may be either coordinate. Fix $\varepsilon\in\{-1,1\}$. For pivot $y$ and other coordinate
$x$, take $\varepsilon p^{v(y)}/y$ and
$\varepsilon p^{\max(v(y)-v(x),0)}x/y$ in their respective positions.
Subtract their digits of degree zero, then subtract the positive-degree
part of each rational constant in the basis $1,z,z^2$.
If the nonconstant part of a resulting expression belongs to $p\mathbb Z_p$,
these subtractions leave its constant term zero.

The calculation for $(z,z^2)$ in \cite[Theorem~6.1]{STY}, with its
cyclic permutation of the coordinates, suggests the following choice
of pivot for the identity row matrix.
\begin{proposition}\label{prop:sty-dense}
For every cubic generator $z$ satisfying Condition H there are a pivot
rule and a dense set of pairs $(x,y)\in\mathbb Q_p^2$ with $1,x,y$ a
basis of $K$ such that, for either sign, every pair in this set has
preperiod one and least period six.
\end{proposition}
\begin{proof}
Whenever exactly one coordinate is a rational multiple of $z$, choose it
as pivot. Extend this rule arbitrarily to the other states.
Put $W=z^2+az$. Take
\[
 (x,y)=(qz,rz^2+sz),\qquad
 q,r\in\mathbb Q^\times,\quad s\in\mathbb Q,\quad
 v(r)=\min\{v(q),v(rz+s)\}.
\]
The three elements $1,x,y$ form a basis since $qr\ne0$.
For $h=\max(v(q)-v(rz+s),0)$ the first transition gives
\[
 (R_0W,Q_0z),\qquad
 R_0=-\frac{\varepsilon p^{v(q)}}{cq},\qquad
 Q_0=\frac{\varepsilon p^h r}{q}.
\]
Both coefficients are units. Here we used
$p^k/z=-(z^2+az+b)/c$.
Thereafter write the coordinates in the order $(Qz,RW)$, recording their
actual positions separately. Since $v(W)=k+v(z+a)\ge k$, the scaling exponent of the nonpivot
ratio is zero. The pivot always lies on $Qz$ and the two positions
interchange at each step. In this order the parameters become
\[
 (Q,R)\longmapsto
 \left(\frac{\varepsilon R}{Q},-\frac{\varepsilon}{cQ}\right).
\]
Two applications give $(-\varepsilon/(cR),-Q/(cR))$, and the third
returns $(Q,R)$. The coordinate positions alternate, since the lines
$\mathbb Qz$ and $\mathbb QW$ are distinct. Thus the least period is
six unless the parameter pair is fixed, in which case it is two.
A fixed pair satisfies $Q^3=-1/c$ and $R=\varepsilon Q^2$.

For density it suffices to approximate a pair $(x_0,y_0)$ of nonzero
$p$-adic numbers. Choose a nonzero rational $q$ arbitrarily close to
$x_0/z$, with the same valuation. If $Q^3=-1/c$ has a rational
solution $Q_*$, also require
$-p^{v(q)}/(cq)\ne Q_*^2$. This excludes at most one $q$ at the
prescribed valuation and ensures that $(Q_0,R_0)$ is not fixed for
either sign. Put $r=p^{\min(v(x_0/z),v(y_0/z))}$ and choose a
rational $s\ne ar$ arbitrarily close to $y_0/z-rz$. Then
$v(rz+s)=v(y_0/z)$, and the displayed basis approximates $(x_0,y_0)$
as closely as desired. Its second coordinate does not lie in
$\mathbb QW$, so the initial pair is outside the cycle for either sign.
\end{proof}

A directed graph gives a criterion for the existence of one pivot rule that works for all bases.
Fix the field, generator and sign. Form the directed graph of ordered bases,
with one edge for each legal pivot. A single pivot rule gives eventual
periodicity for every basis if and only if each vertex reaches a finite
directed cycle. The forward implication follows by following the rule.
For the converse, enumerate the simple directed cycles, which is possible
since $K$ is countable. Retain each cycle disjoint from all those already
retained. Every cycle meets their union, so every vertex has finite
directed distance to it. On each retained cycle follow its edges.
Elsewhere choose an edge that decreases the distance to the union.
This gives one rule on the whole graph. It extends arbitrarily to the
remaining points of $K^2$, since the iterates of a basis are bases.
It remains open whether every basis can reach a cycle.

\section{Counterexamples to a conjecture of Murru and Terracini}\label{sec:jp}
Murru and Terracini \cite[Conjecture~1]{MT20} asked whether the $p$-adic
Jacobi--Perron algorithm terminates or becomes periodic whenever the input
coordinates and $1$ are linearly dependent over $\Q$. They later
studied the simultaneous rational approximations attached to linearly
dependent inputs \cite[Section~4.2]{MT21JP}. Romeo lists the conjecture
in his survey \cite[Conjecture~9.5]{RomeoSurvey}. In dimension two the algorithm
\cite{MT19} takes $a=s(x)$ and $b=s(y)$ and sends $(x,y)$ to
$(1/(y-b),(x-a)/(y-b))$ when $y\ne b$. Thus the predecessor of $(X,Y)$
with digits $(a,b)$ is $(a+Y/X,b+1/X)$.

\begin{theorem}\label{thm:jp}
For every odd prime $p$, the rational line
\[
 p(p-1)\alpha+p\beta+p-1=0
\]
contains uncountably many pairs of $p$-adic Liouville numbers whose
Jacobi--Perron expansions are infinite and not eventually periodic.
On the same line, uncountably many pairs have bounded partial quotients
in the $p$-adic absolute value and expansions that are infinite and
not eventually periodic.
\end{theorem}

For a rational number $m/n$ in lowest terms, put $H(m/n)=\max(|m|,|n|)$.
The $p$-adic irrationality exponent of $x$ is the supremum of the real
numbers $\mu$ for which $0<|x-r|_p<H(r)^{-\mu}$ has infinitely many
solutions $r\in\Q$. A $p$-adic Liouville number has infinite
irrationality exponent.

\begin{proof}
Put $h=(p-1)/p$, $q=h-p/(p-1)$ and $B=h+p\Zp$. Then $q\in B$.
For each $k\ge1$ put
\[
 b_k=\frac{p-1}{2}+p^{-k},\qquad
 a_k=\frac{p^2-3}{2p}-(p-1)p^{-k-1}.
\]
Both digits belong to $\Z[1/p]\cap(0,p/2)$, and
\[
 |b_k|_p=p^k,\qquad |a_k|_p=p^{k+1},\qquad
 pa_k+(p-1)b_k=p^2-p-1 .
\]
For $x\in B$ set $y=-(p-1)x-h$. Then $|x|_p=p$ and
$y\in1+p\Zp$. The pair
$(X,Y)=(a_k+y/x,b_k+1/x)$ has digits $(a_k,b_k)$ since
$y/x,1/x\in p\Zp$. In particular $|X|_p=p^{k+1}$ and
$|Y|_p=p^k$, so $(h+Y/X,1+1/X)$ has digits $(h,1)$. The identity
$pX+(p-1)Y=-1$ puts this last pair back on the original line. Its first
coordinate is
\[
 F_k(x)=q-\frac{x}{(p-1)((a_k-p+1)x-h)}.
\]
The factor $(a_k-p+1)x-h=xX$ has norm $p^{k+2}$, and
$|h/(p-1)|_p=p$. Subtraction gives, for $x,z\in B$,
\begin{equation}\label{eq:jp-similarity}
 |F_k(x)-q|_p=p^{-k-1},\qquad
 |F_k(x)-F_k(z)|_p=p^{-2k-3}|x-z|_p .
\end{equation}
In particular $F_k(B)\subset B$. For every sequence $k_1,k_2,\ldots$,
the nested compact sets $F_{k_1}\cdots F_{k_m}(B)$ have diameters tending
to zero. Their intersection consists of one point $\alpha$. Applying the
predecessor calculation to each tail shows that the expansion of
$(\alpha,-(p-1)\alpha-h)$ consists of the successive blocks
$((h,1),(a_{k_j},b_{k_j}))$. Both steps of every block are defined.
Different sequences give different points since the digits recover each
$k_j$. Restricting to $k_j\in\{1,2\}$ bounds the partial quotients.
An eventually periodic digit sequence has an eventually periodic subsequence
at the odd indices, and hence an eventually periodic sequence of $k_j$.
Only countably many words over $\{1,2\}$ are eventually periodic.

For the Liouville pairs let $k_j$ equal $j!$ or $j!+1$ independently at
each $j$. The pair on the line with first coordinate
$r_m=F_{k_1}\cdots F_{k_m}(q)$ reaches $(q,1)$ after exactly $m$ blocks,
where the algorithm terminates. The $r_m$ are therefore distinct.
Writing $A_k=a_k-p+1$, we have $F_k(x)=h+(b_kx+1)/(A_kx-h)$.
A matrix for this map is
\[
 \begin{pmatrix} hA_k+b_k & 1-h^2\\ A_k &-h\end{pmatrix}.
\]
Since $-p+1<A_k<0$, $0<b_k<p/2$ and $0<h<1$, the sum of the
absolute values in either row is less than $p$. Multiplying by
$p^{k+2}$ makes this matrix integral. The height bound for a product
of these matrices and \eqref{eq:jp-similarity} applied to the tail
after $m$ blocks give
\[
 H(r_m)\le C_p^{m+1}p^{\sum_{j=1}^m k_j},\qquad
 |\alpha-r_m|_p=p^{-k_{m+1}-1-\sum_{j=1}^m(2k_j+3)}
\]
for a constant $C_p$ depending only on $p$. Since
$k_{m+1}/(m+\sum_{j\le m}k_j)\to\infty$, these approximations satisfy
the Liouville inequalities. The map $x\mapsto-(p-1)x-h$ preserves
$p$-adic distances and increases rational heights by at most a constant
factor, so its value at $\alpha$ is also Liouville. The norms
$p^{k_j+1}$ of the partial quotients $a_{k_j}$ are unbounded. For each of the uncountably many choices, the expansion therefore fails to be
eventually periodic.
\end{proof}

At $p=3$ and $p=5$ the line in Theorem~\ref{thm:jp} has equation
$6\alpha+3\beta+2=0$ and $20\alpha+5\beta+4=0$, respectively.
Murru and Terracini give period-two examples on both lines
\cite[Example~1]{MT20}. The question for algebraic inputs remains open.

\begin{proposition}\label{prop:jp-dimension}
For every $\varepsilon>0$, the line in Theorem~\ref{thm:jp} contains
a set of Hausdorff dimension greater than $1/2$ consisting of points whose Jacobi--Perron
expansions are infinite and not eventually periodic. The $p$-adic
absolute values of their partial quotients are bounded in terms of $p$
and $\varepsilon$. For either coordinate $x$ of every point in this set,
\[
 |x-r|_p\gg_{p,\varepsilon}H(r)^{-2-\varepsilon}
 \qquad(r\in\Q).
\]
In particular, both irrationality exponents are at most $2+\varepsilon$.
\end{proposition}

\begin{proof}
For $k\ge1$, replace $p^{-k}$ in the digit formulas by $jp^{-k}$,
where $1\le j<p^k/2$ and $p\nmid j$. Thus
\[
 b_{k,j}=\frac{p-1}{2}+\frac{j}{p^k},\qquad
 a_{k,j}=\frac{p^2-3}{2p}-\frac{(p-1)j}{p^{k+1}} .
\]
Both digits still lie in $(0,p/2)$ and have their previous norms. The
two-step maps $F_{k,j}$ are similarities on $B$ of ratio
$r_k=p^{-2k-3}$. Their images are pairwise disjoint since the second
pair of digits recovers $b_{k,j}$ and hence $k,j$. There are
$N_k=(p-1)p^{k-1}/2$ choices of $j$ because the units modulo $p^k$
occur in pairs $j,p^k-j$.

Choose integers $k_0\ge\max(1,3/\varepsilon)$ and
$K\ge k_0$ with $K-k_0+1>2p^{5/2}/(p-1)$, taking the least
possible values. Restrict to $k_0\le k\le K$. Since
\[
 \sum_{k=k_0}^K N_k r_k^{1/2}
 =\frac{(K-k_0+1)(p-1)}{2p^{5/2}}>1,
\]
there is a unique $s>1/2$ with $\sum_{k=k_0}^K N_kr_k^s=1$.
Assign probability
$r_k^s$ to each symbol $(k,j)$ independently at every position. The
induced measure on the set of infinite expansions gives mass $R^s$ to
each cylinder of ratio $R$. Let $\delta>0$ be the minimum distance
between distinct first images, which are finitely many disjoint compact
sets. In a cylinder of ratio $R$, distinct children are separated by
at least $R\delta$. A ball of radius $u<\delta$ meeting the support
therefore meets only one successive child as long as $u<R\delta$.
At the first prefix with $R\delta\le u$, the ball has mass at most
$R^s\le(u/\delta)^s$. The mass bound gives Hausdorff dimension at
least $s$. Removing the countably many eventually periodic words
preserves this lower bound, and $x\mapsto(x,-(p-1)x-h)$ is an isometry
for the maximum metric on $\Qp^2$.

All partial quotients have $p$-adic absolute value at most $p^{K+1}$.
The integral matrix in the proof of Theorem~\ref{thm:jp}, with the
digits $a_{k,j},b_{k,j}$, still has maximum absolute row sum at most
$p^{k+3}$. Write $S_m=\sum_{i=1}^m k_i$ and $T_m=2S_m+3m$.
For a first coordinate $\alpha$ in our set the first $m$ branches send
$q$ to distinct rational endpoints $r_m$, as in that proof. Hence
\[
 H(r_m)\le H(q)p^{T_m-S_m},\qquad
 |\alpha-r_m|_p\le p^{-T_m}.
\]
Given $r\in\Q$, take the least $m\ge1$ with $p^{S_m}>2H(r)H(q)$,
increasing $m$ by one if $r=r_m$. Clearing denominators gives
\[
 |r-r_m|_p\ge \frac1{2H(r)H(r_m)}>p^{-T_m}\ge |\alpha-r_m|_p .
\]
It follows that $|\alpha-r|_p=|r_m-r|_p>p^{-T_m}$. Our choice of $m$
gives $S_m\le\log_p(2H(r)H(q))+2K$, and
$T_m\le(2+3/k_0)S_m\le(2+\varepsilon)S_m$. The claimed bound follows.
It also holds for $-(p-1)\alpha-h$, since this affine map preserves
$p$-adic distances and changes rational heights by at most a constant
factor in either direction.
\end{proof}

\section{Irreducibility and prime values of a polynomial sequence}\label{sec:poly}
Capuano, Mula, Terracini and Veneziano \cite[Section~4.6.3]{CMTV} study
period-three continued fractions attached to the Pell equation with
$d=a^2+1$. For a positive integer $a$ write
\begin{equation}\label{eq:pell-uv}
 (a+\sqrt d)^{2n}=u_n+v_n\sqrt d .
\end{equation}
For every $n$ we have $u_n^2-dv_n^2=1$ and $u_n-dv_n=f_n(a)$, where the polynomials $f_n$ are defined by
\begin{equation}\label{eq:fn}
 \begin{split}
 f_0(X)&=1,\qquad f_1(X)=-2X^3+2X^2-2X+1,\\
 f_{n+2}(X)&=(4X^2+2)f_{n+1}(X)-f_n(X).
 \end{split}
\end{equation}
Indeed, $(a+\sqrt d)^2$ and $(a-\sqrt d)^2$ have sum $4a^2+2$ and
product $1$. By \cite[Proposition~4.26]{CMTV}, if
$|f_n(a)|=p^s$ for a prime $p$ and $s\ge1$, then
\begin{equation}\label{eq:period-three}
 [\,\overline{a u_n,\ a/f_n(a),\ a v_n}\,]
\end{equation}
converges in $\Qp$ to a square root of $d$. Indeed, putting $D=u_n-v_n$,
the identity $(u_n+v_n)f_n(a)=1-a^2u_nv_n$ gives the period matrix
\[
 \frac{1}{f_n(a)}
 \begin{pmatrix}a&dD\\D&a\end{pmatrix}.
\]
It has determinant $-1$. Since $f_n(a)\equiv1\pmod{2a}$ by
\eqref{eq:fn}, the trace has $p$-adic norm $p^s>1$, and Hensel's lemma
gives two eigenvalues in $\Qp$ of distinct norms. Its fixed points are
$\pm\sqrt d$, both irrational over $\Q$. Each of the three subsequences
of convergents starts at a rational projective point and therefore
tends to the attracting fixed point.

Conjecture~4.29 of \cite{CMTV} asserts that $f_n$ is irreducible for
every $n\ge1$. Their Conjecture~4.30 asks whether, for each fixed
positive integer $a$, infinitely many values $|f_n(a)|$ are prime.

\begin{theorem}\label{thm:irreducible}
For every $n\ge1$, the polynomial $f_n(X)$ is irreducible in $\Z[X]$.
\end{theorem}

\begin{proof}
Consider
\[
 P_n(Z)=Z^{2n+1}-Z^{2n}-Z-1 .
\]
Ljunggren's criterion for quadrinomials with coefficients $\pm1$
\cite[Theorem~1]{Ljunggren}, also stated in \cite[Theorem~1]{FJ},
gives irreducibility over $\Q$ if $P_n$ has no root of unity. If
$P_n(\zeta)=0$ and $|\zeta|=1$, then
$\zeta^{2n}(\zeta-1)=\zeta+1$. Equality of the absolute values of
$\zeta-1$ and $\zeta+1$ gives $\zeta=\pm i$. For these two values
$(\zeta+1)/(\zeta-1)=-\zeta$ is imaginary, whereas $\zeta^{2n}$ is
real. It follows that $P_n$ is irreducible.

Write $x=(Z-Z^{-1})/2$ and $y=(Z+Z^{-1})/2$, so that $y^2=x^2+1$
and $x+y=Z$. Adding and subtracting $(x+y)^{2n}$ and $(x-y)^{2n}$
as in \eqref{eq:pell-uv} gives
$2f_n(x)=(1-y)Z^{2n}+(1+y)Z^{-2n}$. Hence
\begin{align*}
 4Z^{2n+1}f_n\!\left(\frac{Z-Z^{-1}}2\right)
 &=(Z+1)^2-Z^{4n}(Z-1)^2\\
 &=-P_n(Z)\bigl(Z^{2n+1}-Z^{2n}+Z+1\bigr).
\end{align*}
If $z$ is a root of $P_n$, then $x=(z-z^{-1})/2$ satisfies $f_n(x)=0$,
and $z^2-2xz-1=0$. The degree $[\Q(z):\Q(x)]$ is at most $2$ and
divides the odd integer $[\Q(z):\Q]=2n+1$, so it is $1$. Thus
$[\Q(x):\Q]=2n+1=\deg f_n$, the last equality following from
\eqref{eq:fn}. Finally, $f_n(0)=1$ by the recurrence, so $f_n$ is
primitive. Gauss's lemma gives the assertion over $\Z$.
\end{proof}

\subsection{Prime divisors and two specializations}\label{subsec:prime-values}
Fix $a\ge1$, put $d=a^2+1$, and write $\varepsilon=a+\sqrt d$ and
$\eta=(1+\sqrt d)/a$. Since $a\eta=1+\sqrt d$ and
$a\eta^{-1}=\sqrt d-1$, equation \eqref{eq:pell-uv} gives
\begin{equation}\label{eq:fn-unit}
 f_n(a)=\frac{a}{2}\left(\eta\varepsilon^{-2n}
                          -\eta^{-1}\varepsilon^{2n}\right).
\end{equation}
In particular $|f_n(a)|\to\infty$.

\begin{proposition}\label{prop:prime-divisors}
Suppose that a prime $\ell$ divides $f_n(a)$. Then $d$ is a nonzero
square modulo $\ell$. For either square root $t$ of $d$ modulo $\ell$,
put $e=a+t$ and let $r$ be the multiplicative order of $e^4$ in
$\mathbb F_\ell^\times$. For every $m\ge0$,
\[
 \ell\mid f_m(a)\quad\Longleftrightarrow\quad m\equiv n\pmod r,\qquad
 r\mid\frac{\ell-1}{\gcd(4,\ell-1)},\qquad r\nmid 2n .
\]
Consequently, $\ell-1\mid8n$ excludes $\ell$ as a prime divisor of
$f_n(a)$ for every $a$. In particular $3$ and $5$ divide none of these
values.
\end{proposition}

\begin{proof}
We have $\ell\nmid2a$. The congruence $u_n\equiv dv_n\pmod\ell$ and
$u_n^2-dv_n^2=1$ give $a^2dv_n^2\equiv1\pmod\ell$, so
$d=(av_n)^{-2}$ in $\mathbb F_\ell$. Put $w=(1+t)/a$ in that field.
Both $e$ and $w$ are nonzero since $t^2-a^2=1$ and $t^2-1=a^2$.
Substituting $\sqrt d=t$ in \eqref{eq:fn-unit} gives
$\ell\mid f_m(a)$ precisely when $e^{4m}=w^2$. The solutions form the
residue class of $n$ modulo $r$. The group of fourth powers in
$\mathbb F_\ell^\times$ has order $(\ell-1)/\gcd(4,\ell-1)$. Moreover,
$w-w^{-1}=2/a$ and $w+w^{-1}=2t/a$ are nonzero, so $w^2\ne\pm1$.
Thus $e^{8n}=w^4\ne1$, giving $r\nmid2n$ and, by Fermat's theorem,
$\ell-1\nmid8n$.
\end{proof}

Given $B\ge2$, take $n$ to be a positive multiple of all $\ell-1$
for primes $\ell\le B$. Then no prime at most $B$ divides any
$f_n(a)$, simultaneously for all $a\ge1$. For each fixed $a$ there is
therefore an infinite subsequence of pairwise coprime values with
absolute value greater than $1$. At each step choose $B$ larger than
every prime divisor already used and take $n$ sufficiently large.

Let $S_0=S_1=1$ and $S_{m+2}=2S_{m+1}+S_m$. The odd-indexed $S_m$
are the Newman--Shanks--Williams numbers \cite{NSW}. Let $L_m$ denote
the Lucas numbers with $L_0=2$, $L_1=1$. For $d=5$, Capuano, Mula,
Terracini and Veneziano related prime powers in the period-three
problem to Lucas numbers and gave explicit examples for $a=2$
\cite[Examples~4.25 and~4.28]{CMTV}.

\begin{proposition}\label{prop:prime-specializations}
For $n\ge1$ one has
\[
 f_n(1)=-S_{2n-1},\qquad f_n(2)=-L_{6n-1}.
\]
At $a=1$, Conjecture~4.30 of \cite{CMTV} is equivalent to the
infinitude of Newman--Shanks--Williams primes, Question~(D) of
\cite[p.~130]{NSW}. At $a=2$, it is equivalent to the existence of
infinitely many primes $q\equiv5\pmod6$ for which $L_q$ is prime.
\end{proposition}

\begin{proof}
For $a=1$ we have $\eta=\varepsilon=1+\sqrt2$. For $a=2$, putting
$\varphi=(1+\sqrt5)/2$ gives $\eta=\varphi$ and
$\varepsilon=\varphi^3$. The two identities follow from
\eqref{eq:fn-unit} and the usual formulas for $S_m$ and $L_m$. For
odd $r,s>1$, let $A,B$ be the $r$th powers of the two conjugate units
in the relevant formula. Then $(A^s+B^s)/(A+B)$ is a rational
algebraic integer, so $S_r\mid S_{rs}$ and $L_r\mid L_{rs}$.
The inequalities $1<S_r<S_{rs}$ and $1<L_r<L_{rs}$ exclude every
composite odd index. Every prime congruent to $5$ modulo $6$ is of
the form $6n-1$ with $n\ge1$, giving the stated equivalence.
\end{proof}

For $a\ge3$ the numbers $\eta$ and $\varepsilon$ are multiplicatively
independent. Indeed, $\varepsilon>1$ is an algebraic unit. A
nontrivial relation would make a positive power of $\eta$ integral,
hence $\eta$ itself integral, whereas its trace is $2/a$. The question
of infinitely many prime terms for fixed $a$ remains open.

\begin{proposition}\label{prop:fixed-gap}
For every $h\ge1$ there is a least positive integer $C_h$ for which
\[
 \gcd\bigl(f_m(a),f_{m+h}(a)\bigr)\mid C_h
   \qquad (m\ge0,\ a\ge1).
\]
It is effectively computable, and $C_1=1$, $C_2=1$, $C_3=91$,
$C_4=17$.
\end{proposition}

\begin{proof}
Write $T=4X^2+2$, $U_0=0$, $U_1=1$ and $U_{j+1}=TU_j-U_{j-1}$.
Fix $a$ and evaluate the polynomials at $a$. The recurrence and
$f_0=1$ give $\gcd(f_j,f_{j+1})=1$ for every $j$. Since
$f_{m+h}=U_hf_{m+1}-U_{h-1}f_m$, the required gcd is
$\gcd(f_m,U_h)$. Similarly $\gcd(U_h,U_{h-1})=1$. Reducing the same
identity modulo $U_h$ and iterating therefore gives
$\gcd(f_m,U_h)=\gcd(f_b,U_h)$ for $b\equiv m\pmod h$, $0\le b<h$.

For $b\ge1$, $f_b(0)=1$ and $f_b(1)=-S_{2b-1}<0$, so $f_b$ has a
positive real root. For every real $X$, the inequality $T\ge2$ gives
$U_j(X)>U_{j-1}(X)$ for $j\ge1$ by induction. Hence $U_h$ cannot be
divisible by the irreducible polynomial $f_b$, and
$\operatorname{Res}(f_b,U_h)\ne0$. The specialized gcd divides this
resultant by the integral B\'ezout identity for the resultant. The case
$b=0$ contributes $1$. Let $B_h$ be the odd part of the least common
multiple of the absolute resultants for $0\le b<h$. Since $f_m(a)$
is odd, the required gcd equals $\gcd(B_h,f_b(a),U_h(a))$. It therefore
depends only on $m\bmod h$ and $a\bmod B_h$. Taking the least common
multiple over these residue classes gives $C_h$.

For $h=1$ use $U_1=1$. Substituting $U_2=T$, $U_3=T^2-1$ and
$U_4=T(T^2-2)$ gives odd parts $(1,1)$, $(1,91,91)$ and
$(1,17,1,17)$, respectively, in order of increasing $b$. The bounds
for $h=3,4$ are attained, since \eqref{eq:fn} gives
$91\mid\gcd(f_1(48),f_4(48))$ and $17\mid\gcd(f_1(10),f_5(10))$.
\end{proof}

For example, if every prime divisor of $C_1\cdots C_H$ divides $a$,
then every $H+1$ consecutive terms of $(f_m(a))_{m\ge0}$ are pairwise
coprime, since $f_m(a)\equiv1\pmod a$ for every $m$.

\medskip
\noindent\textbf{Funding.} T.~P. acknowledges support from the Croatian Science Foundation under
project IP-2022-10-5008 (TEBAG). He also acknowledges support from the
project ``Implementation of cutting-edge research and its application as
part of the Scientific Center of Excellence for Quantum and Complex
Systems, and Representations of Lie Algebras'' (Grant No.~PK.1.1.10.0004),
co-financed by the European Union through the European Regional
Development Fund under the Competitiveness and Cohesion Programme
2021--2027. This research was funded by the European Union through
NextGenerationEU under the National Recovery and Resilience Plan
2021--2026 (institutional grant of the Faculty of Science, University of
Zagreb, IK IA 1.1.3. Impact4Math).

\end{document}